\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage{amsmath,amssymb,mathtools,mathrsfs,booktabs,microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{
  pdfauthor={JiaRui Fei},pdftitle={Cluster Algebras, Fusion Products, and the X=M Conjecture},
  pdfkeywords={Cluster algebra, Kirillov-Reshetikhin crystal, one-dimensional sum, fusion product, quantum affine algebra, theta basis},
  colorlinks,linkcolor={red!50!black},citecolor={blue!50!black},urlcolor={blue!75!black}}
\numberwithin{equation}{section}
\allowdisplaybreaks

\newtheorem{mainthm}{Theorem}
\newtheorem{maincor}[mainthm]{Corollary}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\begin{document}
\renewcommand{\S}{\ensuremath{\mathsection}}

\title[Cluster Algebras, Fusion Products, and the $X=M$ Conjecture]{Cluster Algebras, Fusion Products,\\ and the $X=M$ Conjecture}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No.~12571038).}

\date{}


\begin{abstract}
We prove the classically restricted $X=M$ conjecture in the seven
exceptional affine types, completing the proof in all affine types.
The coenergy character of a tensor product of Kirillov--Reshetikhin
crystals equals the graded character of the corresponding fusion
product. We compare two theta bases and pass from perfect crystals
to arbitrary widths by characterizing the image of crystal similarity
through divisibility of leading exponents. On cyclic quantum affine tensor products we recover
the grading by counting occurrences of the affine raising generator.
The cyclic module for the quantum parabolic algebra is free over the
polynomial ring in the spectral parameters. Its fiber at the origin
is the common associated graded module.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

The classically restricted $X=M$ conjecture compares two graded
counts of a highest weight multiplicity. The one-dimensional sum $X$
counts classical highest weight elements of a tensor product of
Kirillov--Reshetikhin (KR) crystals by energy. The fermionic formula
$M$ counts rigged configurations by cocharge, after normalization and
inversion of the grading variable. We prove the conjecture in the
seven exceptional affine types
\[ E_6^{(1)},\quad E_7^{(1)},\quad E_8^{(1)},\quad F_4^{(1)},\quad G_2^{(1)},\quad E_6^{(2)},\quad D_4^{(3)}. \]
Together with the nonexceptional theorem of Okado, Schilling and
Scrimshaw \cite[Corollary~4.8]{OSSc}, this proves the identity in
every affine type.

Let $\widehat{\mathfrak g}$ be of any affine type, with affine node $0$
in Kac's numbering \cite[\S2.1]{NaoiD}.
Deleting this node gives the finite Lie algebra $\mathfrak g$.
In untwisted type we number the finite nodes as in Bourbaki, so node $1$
of $G_2$ is short. For $E_6^{(2)}$ and $D_4^{(3)}$ we transpose the
Cartan matrices of $F_4^{(1)}$ and $G_2^{(1)}$, respectively, keeping
their node numbering. Fix finite nodes $r_1,\ldots,r_p$ and positive
integral widths $\mathbf s=(s_1,\ldots,s_p)$. Let
\[ B=B_{\mathbf s}=B^{r_1,s_1}\otimes\cdots\otimes B^{r_p,s_p} \]
be the tensor product of the corresponding KR crystals. Write
$\omega_r$ for the $r$-th finite fundamental weight and $u_B$ for the tensor of the
unique elements of weights $s_j\omega_{r_j}$. We use the energy convention of
\cite{HKOTT} and normalize the energy $D_B$ by $D_B(u_B)=0$. We call $-D_B$ the
\emph{normalized coenergy}.

Let $V_{\mathbf s}$ be the \emph{fusion product} of the restricted KR
modules (Section~\ref{subsec:current}). The cyclic vector and the finite
Lie algebra have degree zero, and the affine raising operator has degree
one. In untwisted type we take distinct support points. For a twist of
order $e$ we translate modules on the simply laced cover to nonzero
points with pairwise distinct $e$-th powers, then restrict to the
twisted current algebra. In $A_{2n}^{(2)}$ we use the \emph{hyperspecial
current algebra} with finite part $C_n$, where $C_1=A_1$.

\begin{mainthm}\label{thm:main}
In every affine type, for all nodes, widths and support points as above,
the graded $\mathfrak g$-character of the fusion product is
\[ \operatorname{ch}_t V_{\mathbf s}=\sum_{b\in B}t^{-D_B(b)}e^{\operatorname{wt}(b)}. \]
Here $\operatorname{wt}(b)$ denotes the finite weight of $b$.
\end{mainthm}

In particular, $D_B\le0$, with equality precisely on the finite
crystal component of $u_B$. Indeed, energy is constant on each finite
component and the degree-zero piece is the simple module of highest
weight $\sum_j s_j\omega_{r_j}$.

Fusing first within groups and then fusing the results preserves the
graded module and its generator (Proposition~\ref{prop:groups}).
In twisted type the first fusion takes place on the simply laced cover.

An element of $B$ is \emph{finite highest} if all raising operators $\widetilde e_i$
at finite nodes kill it. The \emph{classically restricted one-dimensional sum}
$X_\infty(B,\lambda,q)$ counts the finite highest elements of weight $\lambda$
by energy. Let $W$ be the tensor product of quantum affine KR modules corresponding
to $B$. We write $M_\infty(W,\lambda,q)$ for the fermionic formula of Hatayama,
Kuniba, Okado, Takagi and Tsuboi \cite{HKOTT}, recalled in Section~\ref{sec:fermionic}.

The energy of a single factor uses a \emph{reference element}. It admits
no finite lowering, and the number of successive lowerings of color zero
is the minimum level of the factor (Section~\ref{subsec:energy}).
Let $D_{\rm ext}$ be the energy of $u_B$ computed with the same
references and additive constants as in $X_\infty$. Subtracting
$D_{\rm ext}$ gives $D_B$. We use the normalization of
\cite[\S6]{NaoiD} in nonexceptional types.

\begin{maincor}\label{cor:main}
In every affine type, for every dominant finite weight $\lambda$,
\[
 q^{-D_{\rm ext}}X_\infty(B,\lambda,q)
 =\sum_{\substack{b\in B,\ \operatorname{wt}(b)=\lambda\\
         \widetilde e_i b=0\ (i\ne0)}}q^{D_B(b)}
 =M_\infty(W,\lambda,q).
\]
\end{maincor}

In exceptional types the fermionic formulas for fusion multiplicities
give Corollary~\ref{cor:main} from Theorem~\ref{thm:main}. In
nonexceptional untwisted types they give the reverse implication.
In twisted types we compute the fusion grading via Demazure modules
(Section~\ref{sec:fermionic}). Corollary~\ref{cor:main} settles
\cite[Conjecture~3.10(1)]{HKOTT} and also gives
\cite[Conjecture~3.2]{HKOTY} in untwisted exceptional types.
The level-restricted identity in \cite[Conjecture~3.10(2)]{HKOTT}
is a separate question.

\smallskip\noindent\textbf{A filtration on the quantum tensor product.}
Work over $\overline{\mathbb C(v)}$ with $v$ indeterminate. Give the
factors of $W$ nonzero spectral parameters, and let $w$ be the tensor
of nonzero vectors of finite weights $s_j\omega_{r_j}$. We call $W$
\emph{cyclic} if $w$ generates it over the quantum affine algebra
$U'_v(\widehat{\mathfrak g})$ without derivation. In particular, every
simple tensor product is cyclic.

At level zero let $P_v$ be the subalgebra generated by $U_v(\mathfrak g)$,
$K_0^{\pm1}$ and $E_0$. Give $E_0$ degree one and the other generators
degree zero. Filter $W$ by
\[ G_d W=(P_v)_{\le d}w,\qquad G_{-1}W=0. \]
Thus $G_d W$ is spanned by words acting on $w$ with at most $d$
occurrences of $E_0$. We write $\operatorname{gr}_G W$ for the
associated graded $P_v$-module. The grading variable $t$ is
independent of $v$.

\begin{mainthm}\label{thm:quantum}
Let $W$ be a cyclic tensor product of KR modules of any affine type.
Then the filtration $G$ is exhaustive. Up to a graded $P_v$-isomorphism preserving the
generator, $\operatorname{gr}_G W$ depends only on the multiset of pairs
$(r_j,s_j)$. Its cyclic lattice at $v=1$ specializes to $V_{\mathbf s}$
as a graded current module. For every allowed choice of support points,
\[ \operatorname{ch}_t\operatorname{gr}_G W=\operatorname{ch}_t V_{\mathbf s} =\sum_{b\in B}t^{-D_B(b)}e^{\operatorname{wt}(b)}. \]
\end{mainthm}

The spectral parameters are independent of the classical support
points. We take the associated graded at generic $v$, then specialize
the lattice generated by the class of $w$ at $v=1$. In untwisted type
Naoi \cite[Theorem~3.1]{NaoiT} specializes $\ell$-highest weight tensors
with parameters regular and nonzero at $v=1$, grouping the factors by
their values there. We adapt his reduction to rank one. In twisted type
we use the column construction of Proposition~\ref{prop:extra-twisted}.

\smallskip\noindent\textbf{Varying the spectral parameters.}
Multiply $E_0$ on factor $j$ by an independent variable $z_j$.
The action of $P_v$ is defined even when some $z_j$ vanish.
Over the polynomial ring in the $z_j$ let $\mathcal N$ be the
$P_v$-submodule generated by $w$. Its fiber at a point can be larger
than its image in the specialized tensor. Theorem~\ref{thm:family}
gives a single basis of words adapted to the filtration over the whole
parameter space. The fiber at the origin is the graded module of
Theorem~\ref{thm:quantum}. Along $t\mapsto t\mathbf a$ the family is
the Rees module of the filtered fiber at $\mathbf a$, even when the
specialized tensor fails to be cyclic.

\smallskip\noindent\textbf{Earlier work.}
The proof of Okado, Schilling and Scrimshaw \cite{OSSc} uses a
weight-preserving bijection between finite highest elements and rigged
configurations that identifies coenergy with cocharge. In type $E_6^{(1)}$, Okado and Sano \cite{OS} treated tensor powers of
$B^{1,1}$. Scrimshaw studied type $D_4^{(3)}$ in \cite{ScrD} and constructed uniform
bijections for single columns and for factors at minuscule nodes under the hypotheses of
\cite[Theorems~7.18, 7.26 and~7.35]{ScrU}.

Our approach follows the representation-theoretic method of Naoi \cite{NaoiD,NaoiF}, who
proved the identity for types $A_n^{(1)}$ and $D_n^{(1)}$ by comparing the fusion product
and the energy through generalized Demazure modules. See also Lenart and Scrimshaw \cite{LS}
for the relation between higher level KR crystals and Demazure crystals. Fermionic formulas
for the graded multiplicities of the fusion product are known \cite{AK,DFK,NaoiF,Lin}. The
problem is to identify the energy grading, particularly when the levels differ or when some
factors are not perfect.

Chari and Greenstein \cite[\S\S2.7--2.8]{CG} studied generation and minimum
loop degree on simple quantum affine modules. Kashiwara
\cite[Corollary~4.8]{KashLevel} related fundamental crystals to Demazure
crystals. For untwisted types, Naito and Sagaki \cite[Theorem~7.2.2]{NS}
constructed finite quotients of level-zero Demazure modules. Lenart, Naito,
Sagaki, Schilling and Shimozono \cite[Remark~2.29 and Theorem~3.3]{LNSSS} computed their graded
characters. For the antidominant weight in the finite Weyl orbit this gives
a graded quantum model for tensors of fundamental modules. Theorem~\ref{thm:quantum}
uses the given cyclic tensor product and allows arbitrary widths.

For current algebras, Dumanski, Feigin and Finkelberg
\cite[Proposition~3.9]{DFF} prove freeness of global Demazure modules
and identify their fibers at the origin. Their associativity criterion
\cite[Proposition~A.1]{DFF} also relates fusion in groups to a special
fiber.

For full affine gluings, Fei and Liu \cite[Theorem~11.2]{FeiLiuT}
recover the dual of a classical fiber on the parameter torus by
specializing a cyclic lattice along a curve. For quantum loop modules
they characterize the Laurent polynomial cyclic module by reversal
of the factors, assuming that at each point the chosen tensor generates
in some order \cite[Theorem~5.1]{FeiLiuR}. Theorem~\ref{thm:family}
extends the filtered KR family across the coordinate hyperplanes.

\smallskip\noindent\textbf{The role of cluster algebras.}
Sections~\ref{sec:initial}--\ref{sec:widths} treat the exceptional
types. At each untwisted exceptional node the duals of the restricted
KR modules form a graded algebra. The origin and translated seeds of
\cite[\S\S1--4]{KR} give two bases of theta functions
\cite{GHKK,Crystal,Theta}. The first is homogeneous for the current
grading. The second carries the affine crystal operators. Taking the
component of highest dual current degree sends each translated theta
function to a scalar multiple of a distinct theta function at the origin
(Lemma~\ref{lem:initial}).

For a perfect factor this operation commutes up to scalars with the
maximal divided powers in Demazure recursion. After adjoining a highest
weight element on the left, we identify the resulting vertices with a
Demazure crystal. The same induction computes the leading monomials
of matrix coefficients in reduced word coordinates
(Theorem~\ref{thm:single}). Similarity gives the crystal identification
in twisted type.

For several perfect factors the subgraph with the adjoined highest
weight element fixed can have several components. Its arrows determine
the energy only up to a constant on each component. Multiplication
by a frozen variable determines how the combinatorial $R$-matrix
exchanges certain minimal elements. This fixes the relative constants
even when the levels differ
(Theorem~\ref{thm:mixed}). On the module side we split the widths into parts of
equal level. This gives a map from the fusion product to a tensor product of
Demazure modules. We prove injectivity by finding as many distinct leading
monomials on the image as there are crystal elements (Theorem~\ref{thm:fusion}).

\smallskip\noindent\textbf{Arbitrary widths.}
Only $F_4^{(1)}$ and $G_2^{(1)}$ admit nonperfect factors among the exceptional types.
We choose a positive integer $m$ such that multiplying the widths by $m$ makes
every factor perfect.
Crystal similarity embeds the original tensor product in the enlarged one.
We recognize its image by divisibility of the leading exponents by $m$
(Proposition~\ref{prop:congruence}). On the module side the $m$-th power of a
matrix coefficient multiplies its leading exponent by $m$. Matching these
exponents recovers the graded character at the original widths.

Similarity need not preserve reference elements. In fact, we find
two families of counterexamples to the uniqueness conjecture in
\cite[(2.10)]{OSSv}. There are two references for $B^{3,s}$ in
$F_4^{(1)}$ with odd $s\geq3$ and for $B^{1,s}$ in $G_2^{(1)}$
with $s\equiv1\pmod3$, $s\geq4$. We refine the degree formula of
\cite[Theorem~6.2]{KR} to an identity for each string length and use
it to classify the references. Both choices give the same normalized
energy (Theorem~\ref{thm:scaleD}). To prove this we compare each
choice with the energy of a perfect crystal. Finite Weyl group
symmetry and strings of color zero reduce the comparison to a
calculation with level-one extremal vertices (Appendix~\ref{app:energy}).

\section{Current modules and crystals}\label{sec:modules}

\subsection{Conventions}
Let $\widehat{\mathfrak g}$ be an affine Lie algebra. We write
$I=\{0\}\sqcup I_0$ for its nodes, $\mathfrak g$ for the finite simple Lie
algebra on $I_0$, and $w_0$ for the longest element of the finite Weyl group.
The simple roots and coroots are $\alpha_i$ and $h_i$, with Cartan entries
$a_{ij}=\langle h_i,\alpha_j\rangle$. We denote the affine and finite fundamental weights by
$\Lambda_i$ and $\omega_i$, respectively. The affine fundamental weights have degree zero.
Write
\[ \delta=\sum_{i\in I}a_i\alpha_i,\qquad \mathbf c=\sum_{i\in I} k_i h_i \]
for the null root and the central element. The degree operator $\partial$
satisfies $\alpha_i(\partial)=\delta_{i0}$, so $\delta(\partial)=a_0$.
We have $k_0=1$ throughout, and $a_0=1$ except in $A_{2n}^{(2)}$,
where $a_0=2$.
For an affine weight $\nu$, write $\bar\nu$ for its restriction to the
finite Cartan subalgebra and $\deg_\delta\nu=\nu(\partial)/a_0$ for the
coefficient of $\delta$. We call $\nu(\mathbf c)$ its \emph{level}.
On finite crystals we take weights modulo the null root.

Normalize the invariant form by giving long roots squared length two in untwisted type and
short roots squared length two in twisted type. In $A_2^{(2)}$ the unique
finite simple root is long of squared length four. Set
\[
 c_r=\begin{cases}
  2/(\alpha_r,\alpha_r)&\text{in untwisted type},\\
  1&\text{in twisted type},
 \end{cases}
 \qquad \mu_r=c_rw_0\omega_r\quad(r\in I_0).
\]
Let $\omega_r^\vee$ be the fundamental coweight defined by
$\langle\alpha_i,\omega_r^\vee\rangle=\delta_{ir}$ for $i\in I_0$.
In untwisted type the form identifies $w_0\omega_r^\vee$ with $\mu_r$.
In all twisted types $w_0=-1$. We lift finite weights to affine weights
of level and degree zero. As in \cite[\S2.2]{NaoiD}, the translation
$t_\mu$ acts on a weight $\nu$ of level $L$ by
\[ t_\mu(\nu)=\nu+L\mu-\big((\bar\nu,\mu)+L(\mu,\mu)/2\big)\delta. \]
Factor $t_{\mu_r}=w_r\tau_r$ with $w_r$ in the affine Weyl group and $\tau_r$ of length
zero. We use the permutation of $I$ induced by a length-zero element
to relabel colors. When relabeling a highest weight crystal we take the
new highest weight to have degree zero. The extended affine Weyl action
on the highest weight itself can differ from this lift by a multiple of
$\delta$.

Let $V(\Lambda)$ be the integrable highest-weight module of dominant affine highest weight
$\Lambda$, with highest vector $u_\Lambda$. We use the same notation for the highest
element of its crystal $B(\Lambda)$. Let $\mathfrak n^+$ and
$\widehat{\mathfrak n}^+$ be the positive nilpotent subalgebras of $\mathfrak g$
and $\widehat{\mathfrak g}$, respectively. For a Tits representative $\dot w$ of
an affine Weyl group element $w$, we use the convention that the \emph{Demazure module} is
\[ D_w(\Lambda)=U(\widehat{\mathfrak n}^+)\dot w u_\Lambda . \]
Write $\widetilde e_i,\widetilde f_i$ for the crystal raising and lowering
operators of color $i$. The crystal $B_w(\Lambda)$ of $D_w(\Lambda)$
is stable under raising. For a reduced expression
$w=s_{i_1}\cdots s_{i_N}$, it consists of the nonzero elements
$\widetilde f_{i_1}^{\,b_1}\cdots\widetilde f_{i_N}^{\,b_N}u_\Lambda$ with $b_j\geq0$ \cite{KashDem}.
Write $\mathcal F_i S$ for the set obtained from $S$ by adjoining all successive lowerings
of color $i$, and $\mathcal F_w=\mathcal F_{i_1}\cdots\mathcal F_{i_N}$ along the
indicated word.

\subsection{The fusion product}\label{subsec:current}
All current modules are over $\mathbb C$. Let $\mathfrak c$ be the subalgebra
generated by $\mathfrak g$ and the affine raising operator in the derived
affine algebra modulo its center. The root space for $\beta$ has degree
$\beta(\partial)$.

In untwisted type $\mathfrak c=\mathfrak g[u]$.
The \emph{restricted KR module} $K_{r,s}$ is generated by a vector $v_{r,s}$ of degree
zero with relations \cite{CM,FL}
\[
\begin{aligned}
 \mathfrak n^+[u]v_{r,s}&=0,&
 (h\otimes u^j)v_{r,s}&=\delta_{j0}s\omega_r(h)v_{r,s},\\
 (f_i\otimes 1)^{1+s\delta_{ir}}v_{r,s}&=0,&
 (f_r\otimes u)v_{r,s}&=0 .
\end{aligned}
\]
Here $h$ ranges over the finite Cartan subalgebra, $j\geq0$, $i\in I_0$, and $f_i$ are
the finite Chevalley lowering operators. The grading assigns degree $j$ to $X\otimes u^j$.
Write $K_{r,s}(a)$ for pullback by $u\mapsto u+a$.

In twisted type with $a_0=1$, let $\widetilde{\mathfrak g}$ be the
simply laced cover with diagram automorphism $\sigma$ of order $e$.
For $A_{2n-1}^{(2)},D_{n+1}^{(2)},E_6^{(2)},D_4^{(3)}$ the covers
have types $A_{2n-1},D_{n+1},E_6,D_4$, respectively. The order is two
in the first three cases and three in the last. This includes
$A_3^{(2)}\cong D_3^{(2)}$ via $A_3$ and $D_4^{(2)}$ via the
involution of $D_4$ \cite[\S2.2]{FK}. We have
$\mathfrak g=\widetilde{\mathfrak g}^{\sigma}$.
Extend $\sigma$ to the polynomial current algebra by letting it multiply $u$ by a
primitive $e$-th root of unity. Take
\[ \mathfrak c=\widetilde{\mathfrak g}[u]^\sigma,\qquad K_{r,s}(a)=\left.\widetilde K_{\tilde r,s}(a)\right|_{\mathfrak c} \quad(a\ne0), \]
where $\tilde r$ is a covering node over $r$ and the tilde denotes the ordinary restricted
KR module on the cover. Translation is performed on the cover before restriction
\cite[Definition~2.4]{Lin}. Choosing a different lift of the node changes the parameter by an
$e$-th root of unity. Indeed, on an invariant mode $X\otimes u^j$, the diagram
automorphism acts on $X$ by the inverse $j$-th power of that root. The grading on the
covering module absorbs the corresponding rotation of the variable before translation.

In $A_{2n}^{(2)}$ take $e=2$ and use the realization of the
hyperspecial current algebra
$\mathfrak c\subset\mathfrak{sl}_{2n+1}[u,u^{-1}]$ in \cite[\S1.8]{KV}.
Our finite part is $C_n$. The fixed-point realization in \cite[\S5.4]{KR}
has finite part $B_n$ and uses the opposite numbering of the affine diagram.
For $1\le r\le n$, let $K_{r,s}(a)$ be the pullback at $u=a\ne0$
of the simple $\mathfrak{sl}_{2n+1}$-module of highest weight
$s\omega_r^{A_{2n}}$, where $\omega_r^{A_{2n}}$ denotes the
$r$-th fundamental weight of $A_{2n}$. This is the translated KR module on the
cover since the type $A$ module at the origin is an evaluation module
\cite{CM}. Its generator has finite $C_n$-weight $s\omega_r$
by \cite[\S6.4]{KV}. The grading is given by $\partial$. In particular
a root of the form $(\delta-\alpha)/2$ with $\alpha$ a long finite root
has degree one.

Set $e=1$ in untwisted type.
Fix nodes $(r_1,\ldots,r_p)$ and widths $\mathbf s=(s_1,\ldots,s_p)$. Choose support
points $a^{(1)},\ldots,a^{(p)}$ with pairwise distinct $e$-th powers, all nonzero in
twisted type. Following \cite{FeLo}, we define the fusion product by
\[ T_{\mathbf s}=\bigotimes_{j=1}^p K_{r_j,s_j}(a^{(j)}),\qquad F_dT_{\mathbf s}=U(\mathfrak c)_{\le d}v_{\mathbf s},\qquad V_{\mathbf s}=\operatorname{gr}_F T_{\mathbf s}, \]
where $v_{\mathbf s}$ is the tensor of the generators and the filtration uses total current
degree. We also write $v_{\mathbf s}$ for its class in degree zero.
The filtration is exhaustive. For $a_0=1$, high powers of the support
ideals annihilate the translated modules. Interpolation therefore realizes
any prescribed actions on the separate factors. In twisted type one
prescribes the translates of the desired jets at the other points of each
orbit and averages over the cyclic group. For $a_0=2$, simultaneous
evaluation is surjective by \cite[Lemma~6.2]{KV} since the squares of
the support points are distinct. Write
\[ \operatorname{ch}_t V_{\mathbf s} =\sum_{d\ge0}t^d\operatorname{ch}_{\mathfrak g}V_{\mathbf s}[d]. \]

\subsection{The KR crystals}
In untwisted exceptional type we use the translated crystal of
\cite[Theorems~4.24 and~5.6]{KR}. In $E_6^{(2)}$ and $D_4^{(3)}$ we use
the transposed crystal of \cite[Proposition~4.26 and Theorem~5.8]{KR}.
Its finite character agrees with that of $K_{r,s}(a)$ by
\cite[\S5.3.1]{KR}. Working directly in the transposed crystal avoids
choosing a matching between isomorphic finite components.

In both constructions the exact boundary pairs cover all frozen vertices. The integral bar-invariant lifts of the common residue basis that are regular at these vertices form the \emph{global cluster basis} of the quantum upper cluster algebra
\cite[Theorem~1.1 and Corollary~3.4]{FeiLiuG}. In each width this is the upper global basis for the bar and lattice of the seed. Its residues carry the same crystal as the regular theta indices
\cite[Theorem~9.1 and Corollary~9.2]{FeiLiuG}, \cite[\S5]{KR}. We use this identification to pass between the crystal of the quantum module and the classical theta functions.

In nonexceptional types we use the KR crystals of \cite[Theorem~5.1]{NaoiD}.
In every affine type we have
\begin{equation}\label{eq:dimension}
 \dim V_{\mathbf s}=\dim W=|B_{\mathbf s}|.
\end{equation}
Indeed, it suffices to compare dimensions for a single factor.
In untwisted type shift the spectral parameter to $1$ for this
calculation and apply \cite[Proposition~2.8]{NaoiT}.
In twisted type with $a_0=1$, evaluate the folding formula for
$q$-characters \cite[Theorem~8.1]{Her} at all variables equal to one
and apply the untwisted result on the cover.
In $A_{2n}^{(2)}$ the crystal $B^{r,s}$ has the cardinality of the
level-$s$ Demazure crystal for $t_{-\omega_r}$ by
\cite[Theorems~5.12 and~5.13]{NaoiD}. The corresponding Demazure module
is the fusion product of the single covering factor by
\cite[Theorem~7]{KV} with residual weight zero.

Each $B^{r,s}$ is \emph{regular}, meaning that its restriction to any set of colors
of finite type is a disjoint union of highest weight crystals. Tensor products of
KR crystals are connected as affine crystals
\cite[Proposition~5.2 and Theorem~5.8]{KR}, \cite[\S2]{OSS},
\cite[Proposition~5.3]{NaoiD}. We call the unique element
$u_{r,s}$ of finite weight $s\omega_r$ the \emph{top} of $B^{r,s}$, and call the tensor
of these elements the top $u_B$ of $B$.

We write $\varepsilon_i(b)$ and $\varphi_i(b)$ for the maximal numbers of successive
raises and lowerings of color $i$. Thus
$\widetilde e_i^{\max}b=\widetilde e_i^{\,\varepsilon_i(b)}b$.
The \emph{raising and lowering string weights} are
$\varepsilon(b)=\sum_i\varepsilon_i(b)\Lambda_i$ and
$\varphi(b)=\sum_i\varphi_i(b)\Lambda_i$, respectively.
The weight $\varphi(b)-\varepsilon(b)$ has level zero. We often abbreviate its finite part
to $\operatorname{wt}(b)$.
The \emph{minimum level} of $B$ is
$\ell(B)=\min_{b\in B}\varepsilon(b)(\mathbf c)$. The elements attaining the minimum
are the \emph{minimal elements} and form the set $B_{\min}$. A KR crystal $B^{r,s}$
has minimum level $\lceil s/c_r\rceil$ and is \emph{perfect} in the sense of \cite{KKM}
exactly when $c_r\mid s$ \cite[Corollary~6.3, Theorem~6.5 and Corollary~6.7]{KR},
\cite[Theorem~5.12]{NaoiD}.
For a perfect crystal $B$ of level $L$, each of the maps $\varepsilon,\varphi$
restricts to a bijection from $B_{\min}$ onto the dominant classical weights of level $L$.

In $x\otimes y$, the operator $\widetilde e_i$ acts on the left if
$\varphi_i(x)\ge\varepsilon_i(y)$ and on the right otherwise. For $\widetilde f_i$ the
inequality is strict. In particular, with $a_+=\max(a,0)$,
\[
\begin{aligned}
 \varepsilon_i(x\otimes y)&=\varepsilon_i(x)+(\varepsilon_i(y)-\varphi_i(x))_+,\\
 \varphi_i(x\otimes y)&=\varphi_i(y)+(\varphi_i(x)-\varepsilon_i(y))_+ .
\end{aligned}
\]
If $A$ is perfect of level $L$ and $\lambda$ is dominant of that level, the fundamental
isomorphism of perfect crystals \cite{KKM} takes
\[ B(\lambda)\otimes A\xrightarrow{\ \sim\ } B(\varphi(m)), \qquad u_\lambda\otimes m\longmapsto u_{\varphi(m)}, \qquad \varepsilon(m)=\lambda . \]
This is an isomorphism modulo the null root. We will compute the degree in the highest-weight
crystal after choosing a lift of its highest weight.

\subsection{Generic tensor products}\label{subsec:generic}
We collect the facts about quantum KR modules used in
Sections~\ref{sec:energies} and~\ref{sec:quantum}. Write
$\mathbb K=\overline{\mathbb C(v)}$ and $U'=U'_v(\widehat{\mathfrak g})$.
A \emph{loop twist} by $z\ne0$ multiplies $E_0$ by $z$ and $F_0$
by $z^{-1}$ and leaves the other Chevalley generators unchanged.

In a tensor product of KR modules the top weight $\nu=\sum_j s_j\omega_{r_j}$
has multiplicity one. Every finite weight $\mu$ satisfies
$\nu-\mu\in\sum_{i\in I_0}\mathbb Q_{\ge0}\alpha_i$.
Outside type $A_{2n}^{(2)}$ these assertions follow from the highest
$\ell$-weight description \cite{FR,Her}. In $A_{2n}^{(2)}$ the finite node
$r$ corresponds to $i=n-r$ in \cite[Theorem~9.2]{Her}. The finite
highest weights of a factor are $\sum_{j=1}^r m_j\omega_j$ with
$m_j\in\mathbb Z_{\ge0}$ and $\sum_j m_j\le s$, each with multiplicity one.
To see the weight bound, write $\omega_j=\epsilon_1+\cdots+\epsilon_j$
in the usual coordinates. Each $\epsilon_i$ is half a positive long
root, so both $\omega_r$ and every $\omega_r-\omega_j$ with $j\le r$
lie in the indicated cone.

Let $o$ be the node of mark one used for the loop twist in \cite[(4.15)--(4.18) and \S5.2]{Kash}.
As in the proof of \cite[Corollary~5.2]{FeiLiuR}, a twist by $z$
at our node $0$ is conjugate to a twist by $z^{a_0}$
at $o$. Indeed,
$\ell(\overline\alpha_i)=\delta_{i0}-a_0\delta_{io}$ defines a
functional on the affine root lattice modulo $\delta$ since $a_o=1$.
On a factor with top weight $\lambda$, multiplication on weight $\mu$
by $z^{\ell(\mu-\lambda)}$ takes the latter twist to the former and
fixes the top vector.

With independent twists the tensor product is absolutely simple
over $\mathbb K(z_1,\ldots,z_p)$ in every order. The isomorphism
between any two orders is unique once we require it to match the
tensors of the top vectors. Indeed, the independent parameters
$z_j^{a_0}$ place the Drinfeld roots of distinct factors in disjoint
spectral classes modulo powers of the quantum parameter and roots
of unity from the folding.

To apply \cite[Theorem~4.6 and Proposition~4.7]{HerSimple}, choose
a subfield finitely generated over $\mathbb Q$ containing $v$, the
twists, the spectral roots and the entries of the action matrices
and top vectors. Embed it in $\mathbb C$. Spectral separation persists,
as does simplicity of the factors by Burnside's theorem. The cited
results give simplicity of the tensor and an isomorphism between
orders over $\mathbb C$. Multiplicity one permits normalization at
the top. Both the full rank of the span of matrices of words and
the consistency of the linear intertwining equations with this
normalization descend by minors. This gives absolute simplicity and
the unique normalized isomorphism over the stated field.

\section{The current grading on the theta basis}\label{sec:initial}

In Sections~\ref{sec:initial}--\ref{sec:widths} we work in the seven exceptional
types listed in the introduction. Until Section~\ref{sec:twisted} we assume
that the type is untwisted. Fix a finite node $r$.
With $K_{r,0}=\mathbb C$, the \emph{KR Cartan algebra}
$R_r=\bigoplus_{s\geq0}K_{r,s}^*$ has multiplication dual to the
homomorphisms sending the cyclic
vector of $K_{r,s+t}$ to the tensor of the cyclic vectors of
$K_{r,s}$ and $K_{r,t}$, as in \cite[\S1]{KR}. It has two gradings. The \emph{Cartan
degree} of $K_{r,s}^*$ is $s$, and
the dual of the current degree $j$ subspace of $K_{r,s}$ has
\emph{dual current degree} $-j$. Write $K$ for the derivation of the
second grading. Following \cite[(1.2)]{KR}, we let $X\in\mathfrak g[u]$ act by
\[ (\partial_X f)(v)=-f(\varsigma(X)v), \]
where the pinned automorphism $\varsigma$ induced by $-w_0$ acts
coefficientwise on currents. It fixes the affine node.

\subsection{Translation and initial forms}
The seed at the origin and the seed translated to $a\ne0$ give two bases of
$R_r$ consisting of regular theta functions \cite[Theorems~3.13, 4.11 and~4.24]{KR}.
Here \emph{regular} means that the order along every frozen divisor is nonnegative.
The origin basis is homogeneous for $K$. The translated basis carries the
affine crystal, with $E_0(a)=f_\theta\otimes(u+a)$ for a root vector
$f_\theta$ of weight $-\theta$, where $\theta$ is the highest root
\cite[\S4.8]{KR}.

For $0\ne f\in R_r$ let $\operatorname{in}_K(f)$ be its \emph{initial form}, the
homogeneous component of largest dual current degree.

In this subsection $B$ denotes the extended exchange matrix, with rows
indexed by mutable positions and columns by all positions. We write
exponents as row vectors.
A theta function is \emph{pointed} at $g$ if $x^g$ has coefficient one
and every other exponent is $g-nB$ for some integral $n\ge0$.
We call $g$, including its frozen coordinates, the \emph{$g$-vector}.
Both mutable patterns under consideration admit reddening sequences
\cite[proof of Theorem~3.13 and Theorem~4.22]{KR}.
Hence the same theta functions occur for $-B$ \cite[Proposition~1.4]{Theta}.
Their $g$-vectors for $-B$ are the \emph{opposite $g$-vectors}.
We use the ordinary convention for initial forms and the opposite one
for crystal operators. The opposite indices also agree for the translated theta functions and the residues of the global cluster basis. Indeed, the same change of coordinates from the pointed degree in a predecessor seed gives the codegree for both bases
\cite[Lemma~1.2 and Proposition~4.4]{FeiLiuG}, \cite[\S5]{KR}.

\begin{lemma}\label{lem:initial}
In each Cartan degree, $\operatorname{in}_K$ induces a weight-preserving bijection
from the translated theta basis to the origin theta basis up to nonzero scalars.
In the word seeds it is integral linear on ordinary $g$-vectors and
commutes with positive integral dilation on opposite $g$-vectors.
\end{lemma}

\begin{proof}
In the Schubert cell construction of \cite[\S2.1]{KR}, factor
$t_{-\omega_r^\vee}=w'\tau'$ with $\tau'$ of length zero. Choose a reduced
word $w'=s_{i_1}\cdots s_{i_N}$ beginning with $r$, and write
$w_{\leq k}=s_{i_1}\cdots s_{i_k}$ for its prefixes.
Let $\zeta$ be the Schubert divisor section and
$\Delta_k=D_{\Lambda_{i_k},w_{\leq k}\Lambda_{i_k}}$ the corresponding generalized minors.
The exchange matrix $B_{\mathrm{word}}$ on the cell has rows indexed by nonfinal
occurrences of letters \cite[\S1.3, (1.3)]{KR}. Write $\Psi_a$ for source translation
by $a$. Up to nonzero scalars the word coordinates are
\[ x_k^0=\zeta^{\nu_k^0}\Delta_k,\qquad x_k^a=\zeta^{\nu_k^a}\Psi_a(\Delta_k). \]
We adjoin $\zeta$ as the last coordinate in both seeds. The columns $\nu^0,\nu^a$
record the least powers of $\zeta$ that make the respective minors regular.

On the cell, $\Psi_a=\exp(aJ)$ where $[K,J]=-J$ and
$J\zeta=K\zeta=0$ \cite[\S\S4.1 and 4.5]{KR}. Each $\Delta_k$ is a
matrix coefficient between weight vectors and hence is homogeneous for
loop rotation. Write $\kappa_k$ for its degree and
$\kappa=(\kappa_1,\ldots,\kappa_N,0)^{\mathsf T}$. It follows that
\[ \operatorname{in}_K(x_k^a)=\xi_k\zeta^{\eta_k}x_k^0,\qquad \eta=\nu^a-\nu^0,\qquad \xi_k\in\mathbb C^\times. \]
We may take initial forms in the fraction field by dividing initial
forms of numerator and denominator, since the highest homogeneous parts
multiply in a graded domain. For a Laurent monomial of exponent $(g_x,g_\zeta)$, the initial
monomial therefore has exponent given by the unimodular transformation
\[ \Phi(g_x,g_\zeta)=(g_x,g_\zeta+g_x\eta). \]
In particular $\Phi$ takes the exchange matrix for the lifted minors
$(B_{\mathrm{word}}\mid -B_{\mathrm{word}}\nu^a)$ to the
corresponding matrix at the origin. Both matrices annihilate
$\kappa$, by homogeneity at the origin.

If the coefficient of $\alpha_r$ in the highest root is one,
translation fixes the cell functions and the two seeds coincide,
so the initial map is the identity. Otherwise $\zeta$ is mutable in
the translated seed. Let $(\rho,0)$ be its exchange row, $e_\zeta$ the
last coordinate row and $P_a$ the log-canonical matrix of the translated
Poisson bracket. The scale of $\zeta$ is $c_r$, denoted by $t_r$ in
\cite[\S2.5 and Corollary~4.18]{KR}. Compatibility thus gives
$(\rho,0)P_a=-e_\zeta/c_r$. We deduce that
\begin{equation}\label{eq:positive-row}
 (\rho,0)\kappa=1.
\end{equation}
Indeed the logarithmic Hamiltonian $\zeta^{-1}\{\zeta,-\}_a$ has
eigenvalue column $P_a^{\mathsf T}e_\zeta^{\mathsf T}$, whose pairing
with $(\rho,0)$ is $1/c_r$ by skew-symmetry. By the proof of
\cite[Lemma~4.8]{KR}, this Hamiltonian is the conjugate by $\Psi_a$
of $K/c_r$ plus finite Cartan and Cartan degree fields.
The Hamiltonian kills $\zeta$, and the exchange row annihilates both
the finite weights and the Cartan degrees. Hence the same pairing is
$(\rho,0)\kappa/c_r$, proving \eqref{eq:positive-row}.

Let $B^a$ denote the extended exchange matrix, with rows indexed by
mutable positions. In the ordinary pointed expansion
\[ \vartheta_g^a=(x^a)^g\sum_{n\geq 0} c_n (x^a)^{-n B^a}, \qquad c_0=1, \]
the term indexed by $n$ has highest degree $g\kappa-n_\zeta$
when $c_n\ne 0$. The initial monomials are distinct, by full row
rank and injectivity of $\Phi$. The terms contributing in degree
$g\kappa$ are therefore exactly those with $n_\zeta=0$.

We now \emph{freeze} $\zeta$ by deleting its exchange row and keeping its
column. In the column convention $\widetilde B=-(B^a)^{\mathsf T}$, the
freezing operator deletes exactly the terms with $n_\zeta>0$.
By Qin's freezing theorem \cite[Theorem~5.2]{Qin}, the remaining sum before
substitution is the theta function with ordinary $g$-vector $g$ in the
frozen seed. The full row rank hypothesis holds by \cite[Theorem~4.11]{KR}.

After inverting $\zeta$, the frozen seed and the origin seed have
the same principal part. The principal-coefficient theta polynomial
depends only on the principal part and the mutable coordinates of $g$
\cite[\S1, before Lemma~1.1]{Theta}. The map $\Phi$ fixes these
coordinates and identifies the specializing monomials by the exchange
ratio calculation above.
To see why the scalars $\xi_k$ preserve these ratios, first choose the same normalization
for the cell exchanges in the two seeds. This is possible because the translated exchanges
are obtained by applying $\Psi_a$ and taking homogeneous lifts.
The rescaling $x_k^a\mapsto h^{\kappa_k}x_k^a$ fixes $\zeta$
and all exchange ratios for the word. By \eqref{eq:positive-row}, it multiplies
the extra ratio by $h$. We can therefore normalize that ratio as well,
without changing the frozen expansion except by an overall scalar.
We conclude that $\operatorname{in}_K(\vartheta_g^a)$ is proportional to
$\vartheta^0_{\Phi(g)}$.

This last function is regular even at $\zeta=0$, since $R_r$
splits into its current degree subspaces. Finite weights and Cartan
degrees are preserved because both actions commute with $K$.
The bijection follows from injectivity of $\Phi$, since both bases in
Cartan degree $s$ have $\dim K_{r,s}$ elements.

The codegree map from ordinary to opposite $g$-vectors and its inverse
commute with positive dilation \cite[proof of Theorem~11.1]{Theta}.
Changing coordinates in the translated seed and the origin seed thus
preserves this property of $\Phi$.
\end{proof}

\subsection{Similarity and opposition}
We identify each vertex $b\in B^{r,s}$ with the opposite $g$-vector
of the corresponding translated theta function $\vartheta_b^a$.

\begin{lemma}\label{lem:similarity}
For every positive integer $m$, dilation by $m$ gives an injection
$S_m\colon B^{r,s}\longrightarrow B^{r,ms}$, called \emph{similarity}.
It multiplies weights and both string lengths by $m$ and satisfies
\[ S_m\widetilde e_i=\widetilde e_i^{\,m}S_m,\qquad S_m\widetilde f_i=\widetilde f_i^{\,m}S_m \]
on the respective domains.
\end{lemma}
\begin{proof}
The opposite $g$-vectors of regular theta functions form the set of lattice
points of a homogeneous cone \cite[Proposition~3.11]{KR}. Cartan degree and
finite weight are linear, and tropical changes of chart are homogeneous.
In a chart adapted to the lowering operator of color $i$, $\varphi_i$
is a coordinate and each lowering adds a fixed vector \cite[(4.8)]{KR}.
Thus a lowering becomes $m$ successive lowerings. The finite weight
determines the level-zero weight, so
$\varepsilon_i=\varphi_i-\langle h_i,\operatorname{wt}\rangle$
also scales by $m$. Reversing the arrows gives the raising identity.
\end{proof}

We use the following consequence of \cite[Lemmas~5.4--5.5 and Proposition~5.7]{KR}
here and in Section~\ref{sec:mixed}. Let $V$ be the simple quantum KR module
of \cite[Theorem~5.6]{KR} with its upper crystal basis.
Suppose a pullback of $V$ by an algebra automorphism has the same finite
character and a connected upper crystal basis. Its highest finite weight is
$s\omega_r$, and the weight $s\omega_r-\alpha_r$ occurs once.
Hence the pullback is a loop rotation of $V$. The rotation parameter is a
unit at the crystal limit, and an identification normalized on the top line
matches the residue lines. We can therefore read off a crystal isomorphism
from the effect of the pullback on the arrows.

\begin{lemma}\label{lem:duality}
There is a unique \emph{opposition involution} $d$ of $B^{r,s}$ with
\[ \operatorname{wt}(db)=w_0\operatorname{wt}(b), \qquad d\widetilde f_i=\widetilde e_{\varsigma(i)}d. \]
It satisfies $d S_m=S_m d$.
\end{lemma}

\begin{proof}
Pull $V$ back by the algebra automorphism
\[ E_i\longmapsto F_{\varsigma(i)},\qquad F_i\longmapsto E_{\varsigma(i)},\qquad K_i\longmapsto K_{\varsigma(i)}^{-1}. \]
The same lattice and residue basis give the reversed crystal with
colors permuted by $\varsigma$. Indeed, at position $j$ from
the top of an upper string of length $N$, the raising and lowering
coefficients are the quantum integers $[j]_i$ and $[N-j]_i$.
Reversing the string interchanges these coefficients.

The weights correspond under $-\varsigma=w_0$, so the finite character
is unchanged. The preceding comparison gives $d$. The image of the top
vertex is prescribed by its weight, and connectedness then determines
the map. In particular $d^2=1$. The two maps $dS_m$ and $S_md$
both take the top vertex to the unique vertex of finite weight
$msw_0\omega_r$. They agree along every path from the top by the
similarity identities.
\end{proof}

We regard $f_b=\operatorname{in}_K(\vartheta_{db}^a)\in K_{r,s}^*$ as an ordinary
linear functional. It is supported on finite weight
$\operatorname{wt}(b)$. Indeed, a functional supported on weight $\nu$ has weight
$w_0\nu$ under the action $\partial_X$. Write $d_b$ for the current degree
supporting $f_b$ and $J_s(b)$ for the opposite $g$-vector of the origin
theta function proportional to $f_b$. By Lemmas~\ref{lem:initial} and~\ref{lem:duality},
$J_s$ is a bijection onto the opposite $g$-vectors of the origin theta
basis in Cartan degree $s$, and
\[ J_{ms}(S_m b)=mJ_s(b). \]

\section{The Demazure crystal of a perfect factor}\label{sec:single}

Let $s=c_rL$ with $L$ a positive integer and set $B=B^{r,s}$.
Write
\[ \mu=w_0\omega_r^\vee=c_rw_0\omega_r,\qquad t_\mu=w\tau,\qquad \lambda=L\Lambda_{\tau(0)}, \]
using the invariant form to identify coweights with weights.
We let the affine Weyl group element $w$ act on $V(\lambda)$ through a Tits
representative. The length-zero factor $\tau$ enters through the highest weight
$\lambda$. On the Schubert cell for the dual algebra of \cite[\S2.1]{KR} the
corresponding translation vector is $\varsigma(\mu)=-\omega_r^\vee$. These two
translation vectors can differ in type $E_6$.

By \cite[Theorem 4]{FL},
$K_{r,s}$ identifies with $D_w(\lambda)$ as a current module.
The extremal vector $\dot w u_\lambda$ is in current degree zero,
as is its finite highest weight translate. We write $E_i,F_i$ for
the Chevalley operators on $V(\lambda)$, and choose the Tits
representatives
\[ \dot s_i=\exp(E_i)\exp(-F_i)\exp(E_i),\qquad q_i(z)=\exp(zE_i)\dot s_i. \]

For a word $\mathbf i=(i_1,\ldots,i_k)$ and a crystal vertex $x$
define successively
\[ x_1=x,\qquad p_j=\varphi_{i_j}(x_j),\qquad x_{j+1}=\widetilde e_{i_j}^{\,\varepsilon_{i_j}(x_j)}x_j . \]
We call $(p_1,\ldots,p_k)$ the \emph{opposite string parameters}
of $x$ for this word. Thus we count available lowerings before
raising maximally. The reason for counting in this direction is already
visible in rank one. For an $i$-highest vector $u$ of $h_i$-weight
$N$, write $F_i^{(h)}=F_i^h/h!$. Then
\[ q_i(z)u=(-1)^N\sum_{h=0}^N z^{N-h}F_i^{(h)}u . \]
At the vertex $h$ steps below the top, the exponent $N-h$ is exactly
the number of available lowerings. For several variables we use lexicographic
order with $z_1$ first.

\begin{theorem}\label{thm:single}
The perfect crystal isomorphism
\[ B(L\Lambda_0)\otimes B \ \xrightarrow{\sim}\ B(\lambda) \]
modulo the null root identifies $u_{L\Lambda_0}\otimes B$ with
$B_w(\lambda)$. For any reduced word
$w=s_{i_1}\cdots s_{i_k}$ and any $b\in B$, the polynomial
\[ f_b\big(q_{i_1}(z_1)\cdots q_{i_k}(z_k)u_\lambda\big) \]
is nonzero. Its highest monomial has exponent equal to the opposite
string parameters of $u_{L\Lambda_0}\otimes b$.
\end{theorem}

We prove both assertions by induction on the word. At each step we must show
that the highest possible component of a divided power on the dual is nonzero.

\subsection{A comparison of divided powers}
Write $D=D_w(\lambda)$ and $L_i=L\delta_{i0}$. On the weight space
supporting $f_b$, the coroot $h_i$ has value
$H_i(b)=L_i+\varphi_i(b)-\varepsilon_i(b)$, since the coefficient
of the central element in $h_0$ is one.
Let $fE_i^j$ denote precomposition by $E_i^j$, and set
$\rho_i(f)=\max\{j\geq 0:fE_i^j\ne0\}$ for $0\ne f\in D^*$.
Write $E_i^{(p)}=E_i^p/p!$, and use $\propto$ for equality up
to a nonzero scalar.

\begin{lemma}\label{lem:single-power}
For $b\in B$ let $p=\varphi_i(b)$. Then
$\rho_i(f_b)\leq p$. If $\varepsilon_i(b)\geq L_i$, then
\[ \rho_i(f_b)=p,\qquad f_bE_i^{(p)}\propto f_{\widetilde f_i^{\,p} b}. \]
\end{lemma}

The inequality $\varepsilon_i(b)\geq L_i$ is precisely the condition for the
tensor rule to select the right factor for lowering in $u_{L\Lambda_0}\otimes b$.

\begin{proof}
Let $X$ be the translated raising operator of color $\varsigma(i)$ on $D^*$.
Its component of highest dual current degree is $f\mapsto C_i fE_i$, of degree
$\delta_{i0}$, for a scalar $C_i\ne0$. In finite colors this follows from the
contragredient action and the relabeling by $\varsigma$. In color zero
the term $a f_\theta$ in $E_0(a)$ has degree zero. Thus the component of
$X^j\vartheta_{db}^a$ in degree $-d_b+j\delta_{i0}$ is $C_i^j f_b E_i^j$,
which may vanish.

By \cite[Theorem~4.24]{KR} the translated theta basis is a \emph{perfect basis}
for $X$. In particular the last nonzero divided power of $X$ on a basis vector
is proportional to the basis vector at the top of its crystal string. For
$\vartheta_{db}^a$ the exponent of this power is
$\varepsilon_{\varsigma(i)}(db)=p$. Taking $j=p+1$ proves the upper bound.

We show that the last power survives passage to initial forms when
$H=H_i(b)\le p$, or equivalently $\varepsilon_i(b)\ge L_i$.
Write $D_h$ for the $h_i$-eigenspace of eigenvalue $h$.
On each simple $\mathfrak{sl}_2$-summand of $V(\lambda)$, the map from
weight $H-2p$ to weight $H$ given by $E_i^p$ is injective since
$H-2p\le -H$. Restricting to $D$ and dualizing gives a surjection
$(D_H)^*\to(D_{H-2p})^*$.

The upper bound kills all $f_x$ with $\varphi_i(x)<p$.
The remaining vectors in $(D_H)^*$ are indexed by the left side of the bijection
\[ \{x\in B:H_i(x)=H,\ \varphi_i(x)\ge p\} \xrightarrow{\ \widetilde f_i^{\,p}\ } \{y\in B:H_i(y)=H-2p\}. \]
Indeed every $y$ on the right satisfies
$\varepsilon_i(y)=\varphi_i(y)+L_i-H+2p\ge p$.
By Lemma~\ref{lem:initial} there are exactly $\dim D_{H-2p}$ such vectors.
Their images therefore form a basis. In particular $f_b E_i^p\ne0$.

By perfectness of the basis and Lemma~\ref{lem:duality} we have
\[ X^{(p)}\vartheta_{db}^a\propto \vartheta_{\widetilde e_{\varsigma(i)}^{\,p}db}^a =\vartheta_{d\widetilde f_i^{\,p}b}^a. \]
We have just shown that the component of largest possible degree on the
left is nonzero. Taking that component proves the assertion.
\end{proof}

\subsection{The highest weight line}
By \cite[Theorems 5.6 and 6.5]{KR}, $B$ is perfect of level $L$.
The fundamental isomorphism theorem for perfect crystals \cite{KKM},
in the form recalled in \cite[Theorem 5.11]{NaoiD}, identifies
$B(L\Lambda_0)\otimes B$ with a highest weight crystal modulo
$\delta$. Its highest vertex is $u_{L\Lambda_0}\otimes g$, where
$\varepsilon(g)=L\Lambda_0$.

Write $C=u_{L\Lambda_0}\otimes B$. A raise on the first factor vanishes, so
every nonzero raise from $C$ stays in $C$. It takes the second factor from
$b$ to $b'=\widetilde e_i b$, with $\varepsilon_i(b)>L_i$.
For $p=\varphi_i(b)$, Lemma~\ref{lem:single-power} gives
\[ f_{b'} E_i^{(p+1)}\propto f_b E_i^{(p)}, \]
since $\widetilde f_i^{\,p+1}b'=\widetilde f_i^{\,p}b$.
Precomposition with $E_i$ lowers the supporting current degree by
$\delta_{i0}$ whenever the result is nonzero. Comparing the
degrees of the two nonzero functionals gives
\[ d_{b'}-(p+1)\delta_{i0}=d_b-p\delta_{i0},\qquad d_{b'}=d_b+\delta_{i0}. \]
Every vertex of $C$ raises to $u_{L\Lambda_0}\otimes g$.
It follows that $d_g$ is maximal and that every vertex of maximal
degree reaches the highest vertex using only finite colors.

On the affine weight space of weight $\nu$ in $D$, the current
degree equals $\deg_\delta\nu-\deg_\delta(w\lambda)$, since
$\dot w u_\lambda$ has current degree zero and each current mode
changes both degrees by the same amount.
Now $u_\lambda\in D$, and the subspace of largest current degree
in $D$ lies in the finite highest weight module generated by
$u_\lambda$ inside $V(\lambda)$. All its finite weights are
therefore at most $\bar\lambda$ in dominance order.
Some $f_b$ is nonzero on $u_\lambda$, so $b$ has maximal degree
and finite weight $\bar\lambda$. The finite raising path
from $b$ to $g$ forces $g$ to have this same finite weight. The
corresponding line in the maximal degree is one-dimensional. We obtain
\[ f_g(u_\lambda)\ne0,\qquad L\Lambda_0+\varphi(g)-\varepsilon(g)=\lambda\pmod{\mathbb Z\delta}. \]
We may thus use the fundamental isomorphism to regard $C$ as a
subset of $B(\lambda)$.

\subsection{Induction on a reduced word}
\begin{proof}[Proof of Theorem~\ref{thm:single}]
For each suffix $v=s_{i_j}\cdots s_{i_k}$ of the given word, let
$P_v=q_{i_j}(z_j)\cdots q_{i_k}(z_k)u_\lambda$.
This polynomial takes values in $D_v(\lambda)$. Indeed, moving the
Tits representatives to the right leaves exponentials of root vectors
for the inversion roots of the reduced suffix, all of which are positive.
Demazure recursion gives $D_v(\lambda)\subseteq D_w(\lambda)$ for every such suffix,
so we can evaluate the functionals $f_b$ on $P_v$.
We prove that $B_v(\lambda)\subseteq C$ and that the assertion on
leading exponents holds for $f_b(P_v)$ whenever
$u_{L\Lambda_0}\otimes b\in B_v(\lambda)$. The empty suffix is the
highest weight line just considered.

Extend the suffix on the left to $s_i v$ with length increased by
one. The module $D_{s_i v}(\lambda)$ contains $D_v(\lambda)$ and
is stable under the full $\mathfrak{sl}_2$ of color $i$. In fact
$\dot v u_\lambda$ is $i$-highest, and the extremal generator of
$D_{s_i v}(\lambda)$ is at the bottom of its string. Stability follows
by commuting $F_i$ past the positive simple generators. On crystals,
$B_v(\lambda)$ is closed under raising and $B_{s_i v}(\lambda)$
is obtained by closing it under $\widetilde f_i$
\cite[\S4]{NaoiD}.

For $u_{L\Lambda_0}\otimes b\in B_v(\lambda)$, the induction
hypothesis implies that $f_b$ restricts nontrivially to
$D_{s_i v}(\lambda)$. We claim that
\begin{equation}\label{eq:boundary-inequality}
  \varepsilon_i(b)\geq L_i.
\end{equation}
Otherwise $H_i(b)>\varphi_i(b)$. In the ordinary contragredient
of this rank-one module the restriction has weight $-H_i(b)$.
A nonzero vector of weight $-H$ with $H>0$ can be raised at
least $H$ times, as is seen in each irreducible summand.
This contradicts the upper bound of Lemma~\ref{lem:single-power}.

Start now at an $i$-highest vertex $u_{L\Lambda_0}\otimes b$ of
$B_v(\lambda)$. By \eqref{eq:boundary-inequality} and the tensor
rule we have $\varepsilon_i(b)=L_i$. All lowerings act on the
right, so the entire string has vertices $u_{L\Lambda_0}\otimes x$
with $x=\widetilde f_i^{\,h} b$ and $0\leq h\leq N=\varphi_i(b)$.
These strings exhaust $B_{s_i v}(\lambda)$, proving the required
inclusion.

For such a vertex let $p=\varphi_i(u_{L\Lambda_0}\otimes x)
=\varphi_i(x)=N-h$. By Lemma~\ref{lem:single-power},
$f_x E_i^{(p)}\propto f_b E_i^{(N)}$.
On $D_{s_i v}(\lambda)$ the functional $f_b$ has dual
weight $-N$ and raising degree at most $N$. It therefore lies in
the sum of lowest lines of the simple rank-one summands of highest
weight $N$. In particular
\[ f_b E_i^{(N)}\dot s_i=(-1)^N f_b \qquad\text{on }D_{s_i v}(\lambda). \]
Indeed $\dot s_i v'=(-1)^N F_i^{(N)}v'$ and
$E_i^{(N)}F_i^{(N)}v'=v'$ on every such highest line. The polynomial $f_x(q_i(z)P_v)$
has degree at most $p$ in its first variable $z$. Its coefficient
of $z^p$ is therefore a nonzero multiple of $f_b(P_v)$. The latter polynomial is nonzero by
induction. This proves the formula for the highest monomial, since
maximal raising of $u_{L\Lambda_0}\otimes x$ in color $i$ returns
$u_{L\Lambda_0}\otimes b$.

At the full word we have $B_w(\lambda)\subseteq C$. Equality
follows from
\[ |B_w(\lambda)|=\dim D_w(\lambda)=\dim K_{r,s}=|B|=|C|, \]
by the Demazure character formula for crystals
\cite[\S4]{NaoiD} and \cite[Theorem~4.24]{KR}.
\end{proof}

\subsection{The twisted types}\label{sec:twisted}

We compare each exceptional twisted type with the untwisted type having
the same finite Weyl group. We use the node numbering of the ambient
type, as in \cite[Table~2]{KR}. On the finite diagram of the fixed-point
algebra this reverses Bourbaki's numbering.
\[
\begin{array}{ccl}
\toprule
 \text{Type}&\text{Ambient type}& (t_0,\ldots,t_n)\\
\midrule
 E_6^{(2)}& F_4^{(1)}&(1,1,1,2,2)\\
 D_4^{(3)}& G_2^{(1)}&(1,3,1)\\
\bottomrule
\end{array}
\]
Here $t_i$ is the length multiplier in color $i$. We use a superscript ${\rm amb}$ for
ambient weights. Every width is perfect in the two twisted types.

\begin{proposition}\label{prop:twist}
In either twisted type the perfect crystal isomorphism
$B(s\Lambda_0)\otimes B^{r,s}\simeq B(s\Lambda_0)$
identifies $u_{s\Lambda_0}\otimes B^{r,s}$ with
$B_{t_{-\omega_r}}(s\Lambda_0)$.
\end{proposition}

\begin{proof}
If $A$ is the ambient Cartan matrix, the twisted matrix is $A^{\mathsf T}$. Since
$t_i A_{ji}=t_j A_{ij}$ and the ambient marks and comarks satisfy
$t_i k_i^{\rm amb}=a_i^{\rm amb}$, the assignment
\[ \psi(\Lambda_i)=t_i\Lambda_i^{\rm amb},\qquad \psi(\delta)=\delta^{\rm amb} \]
preserves levels and gives $\psi(\alpha_i)=t_i\alpha_i^{\rm amb}$.
It intertwines the Weyl group actions. It is an isometry on the finite part since the squared
root lengths are $2t_i$ and $2/t_i$, respectively. In particular the translations by
$-\omega_r$ and $-t_r\omega_r^{\rm amb}$ correspond. There is no length-zero permutation
in either type.

By \cite[Proposition~4.26, Theorem~5.8 and Corollary~6.7]{KR} there is a similarity
$B^{r,s}\longrightarrow B_{\rm amb}^{r,t_rs}$ multiplying both string lengths and
each arrow in color $i$ by $t_i$. The ambient crystal is
perfect of level $s$. On minimal elements the maps $\varepsilon$ and $\varphi$
agree by \cite[Corollary~6.7]{KR}. This gives the stated target
of the perfect crystal isomorphism.

Raise $u_{s\Lambda_0}\otimes b$ maximally along a reduced word for $t_{-\omega_r}$. At
each step the left entry stays fixed, with raising length on the tensor given by
$(\varepsilon_i(b)-s\delta_{i0})_+$ for the current right entry $b$. The ambient
calculation follows these steps with the indicated multipliers and reaches the highest vertex
by Theorem~\ref{thm:single} and Demazure recursion \cite[\S4]{NaoiD}. Thus the resulting right entry has raising lengths at most
$s\delta_{i0}$ in every color. The twisted tensor has reached its highest vertex as well.
Reversing the raises proves containment in the required Demazure crystal.

For the reverse inclusion, apply \cite[Theorem~7]{KV} with one covering factor of
width $s$ and residual weight zero. The dominance condition reduces to dominance of
$s\Lambda_0$. By \cite[Theorem~4]{FL} the covering factor is the ordinary level-$s$
Demazure module. Thus the associated graded of $K_{r,s}(a)$ is
$D_{t_{-\omega_r}}(s\Lambda_0)$ up to a grading shift. By \eqref{eq:dimension} the
two finite crystals in the inclusion have the same cardinality.
\end{proof}

\section{Local and intrinsic energies}\label{sec:energies}

\subsection{The local energy}
For KR crystals $A,B$, the \emph{combinatorial $R$-matrix} is the affine crystal
isomorphism $R_{A,B}\colon A\otimes B\to B\otimes A$. We write
$R_{A,B}(x\otimes y)=y'\otimes x'$.
We use the \emph{local energy} $H=H_{A,B}$ normalized to vanish on $u_A\otimes u_B$.
If $\widetilde e_i$ is defined on $z=x\otimes y$, let $I_L,I'_L$ be the indicators that it
acts on the left in $z,R_{A,B}z$, respectively. Our convention is
\begin{equation}\label{eq:local}
 H(\widetilde e_i z)-H(z)=\delta_{i0}(I_L+I'_L-1).
\end{equation}
Thus the energy decreases by one when $\widetilde e_0$ acts on the right both times.

Use the upper crystal bases of \cite[\S5]{KR}. If the two quantum realizations require different roots of $v$, we extend both lattices to the local ring in a common parameter $v^{-1/N}$ at zero. Reduction modulo $v^{-1/N}$ preserves the residue bases, and the rank-one string decompositions commute with scalar extension. The two tensor crystals thus remain connected. Choose weight lifts of the top vertices.
Their total weight has multiplicity one by Section~\ref{subsec:generic}.
Thus \cite[Theorem~4.1]{FeiLiuR} gives the normalized rational
intertwiner, the crystal exchange and the local coenergy $\mathcal H$.

In the upper convention of \cite[(1.6)]{FeiLiuT}, a raise on
$y\otimes x$ acts on the left precisely when
$\varepsilon_i(y)>\varphi_i(x)$. We therefore read $x\otimes y$
in reverse order. The indicators for acting on the left become $1-I_L$
and $1-I'_L$, so the increment of $\mathcal H$ is
$\delta_{i0}(1-I_L-I'_L)$. Hence
$H(x\otimes y)=-\mathcal H(y\otimes x)$ satisfies \eqref{eq:local}
and vanishes at the top.

Connectedness and normalization imply uniqueness. In particular $R_{A,A}$ is the identity on
ordered pairs of vertices, $R_{B,A}$ is inverse to $R_{A,B}$, and
$H_{B,A}R_{A,B}=H_{A,B}$.
For two tensors $P,Q$ we move $Q$ across $P$ to the left by successive exchanges. The
sum of the local energies at the crossings satisfies \eqref{eq:local}. Indeed at a crossing
the change in the indicator that the active factor belongs to $Q$ is $I_L+I'_L-1$ if the arrow
acts in this pair, and zero otherwise. These changes telescope, and the sum of the energies
vanishes at the top.

A vertex of the \emph{affinization} is a pair $(b,p)$ with $p\in\mathbb Z$.
A raise of color zero increases $p$ by one, and all other raises preserve
it. The affinized exchange sends $(p,q)$ to $(q+H,p-H)$.
Equation~\eqref{eq:local} says precisely that this exchange commutes with the arrows. For
three factors the two braid products agree on the top with arbitrary exponents. Their
underlying maps therefore agree by connectedness. Along either route the final exponents
differ from the permuted initial exponents by functions of the three crystal vertices. These
functions have the same increments on both routes and vanish on the top. This proves the braid
relation, also when any of the three factors is itself a tensor.

\subsection{Intrinsic energy}\label{subsec:energy}
For a single KR crystal $C$, a reference element is a vertex $v_C$ with
$\varphi(v_C)=\ell(C)\Lambda_0$. It is unique when $C$ is perfect.
Section~\ref{sec:intrinsic} proves existence and independence of the choice at the
remaining widths. Fix such an element and define the \emph{intrinsic energy} by
\begin{equation}\label{eq:intrinsic}
\begin{aligned}
 D_C(b)&=H_{C,C}(v_C\otimes b)-H_{C,C}(v_C\otimes u_C),\\
 D_{P\otimes Q}(x\otimes y)&=D_P(x)+D_Q(y')+H_{P,Q}(x\otimes y),
 \qquad R_{P,Q}(x\otimes y)=y'\otimes x'.
\end{aligned}
\end{equation}
The normalization gives $D_P(u_P)=0$. The recursion is associative. In the two bracketings
of three factors, the first two intrinsic terms agree, and the third is evaluated at the same
vertex by the braid relation. Subtract the common energy of the first two factors at their
original crossing. Equality of the remaining local contributions is equality of the outgoing
exponent of the third factor on the two braid routes. Thus we can move each factor separately
to the front, starting each time with the original tensor, and add the local terms encountered
and the intrinsic energy of that factor at the front. This is the tensor formula of
\cite[(3.8)]{HKOTT} with our normalization. The two-factor recursion is invariant under
exchange by the inverse identities above. Associativity and uniqueness of normalized local
energy under strict isomorphisms preserving the top now give invariance under arbitrary
reorderings. For the recursion and the following increment formula in
nonexceptional types, see \cite[Proposition~6.3 and Lemma~6.4]{NaoiD}.

\begin{lemma}\label{lem:increment}
Suppose that $L$ bounds the minimum levels of the individual factors of $P$ from above.
For any existing raise with $i\ne0$ or $\varepsilon_0(b)>L$, we have
\[ D_P(\widetilde e_i b)-D_P(b)=-\delta_{i0}. \]
\end{lemma}
\begin{proof}
For a single factor the raise in $v_C\otimes b$ acts on the right, before and after
exchange. For a tensor, whenever the raise acts on the left, the entire raising length of the
tensor is that of its left entry. Thus by induction the two intrinsic contributions in
\eqref{eq:intrinsic} change by a total of $-\delta_{i0}(I_L+I'_L)$. Adding \eqref{eq:local}
proves the formula.
\end{proof}

\begin{lemma}\label{lem:scaleH}
In untwisted type the similarity of Lemma~\ref{lem:similarity}, applied factor by factor,
commutes with exchange and satisfies
\[ H_{mP,mQ}(S_m x\otimes S_m y)=mH_{P,Q}(x\otimes y), \]
where $mP$ denotes multiplication of every width by $m$.
\end{lemma}
\begin{proof}
In the tensor rule a strict inequality has gap at least $m$ after dilation. For a weak
inequality, the first operation preserves the selected side for the next operation. Thus all
$m$ operations are on the same side. This proves similarity for tensors and shows that the
two compositions with exchange agree along every path from the top. The $m$ successive
applications of \eqref{eq:local} have the same indicators as the original arrow. The assertion
follows by connectedness.
\end{proof}

\section{Perfect crystals of unequal levels}\label{sec:mixed}

In all seven types the one-factor isomorphisms of
Theorem~\ref{thm:single} and Proposition~\ref{prop:twist} can be iterated in order of decreasing level.
The resulting subset of a tensor product of highest weight crystals can
have several connected components. To compare its grading with the
energy, we must determine the relative shifts of these components.
We do so by computing the effect of adjoining a minimal element on
the left.

\subsection{Diagram automorphisms}

Fix a finite node $r$ and write
\[ A_L=B^{r,c_rL},\qquad \mu=c_rw_0\omega_r,\qquad t_\mu=w\tau , \]
where $w$ belongs to the affine Weyl group and $\tau$ has length
zero. We also use $A_0$ for the one-element crystal of weight zero.
Recall from \cite[Corollary~6.3, Theorem~6.5 and Corollary~6.7]{KR} that $A_L$
is perfect of level $L$ for $L>0$, and
\[ \varphi(a)=\tau\varepsilon(a)\qquad (a\in (A_L)_{\min}). \]
Thus the \emph{associated automorphism} $\varepsilon\circ\varphi^{-1}$
of \cite[\S2.4]{OSS} is $\tau^{-1}$ on weights of level $L$.
In twisted type $\tau=1$. To check the direction in untwisted type, note that the frozen monomial formula
gives $\varphi=\pi\varepsilon$ on minimal elements for a length-zero
element $\pi$ independent of $L$.
By Theorem~\ref{thm:single}, the highest vertex of
$B(\Lambda_0)\otimes A_1$ has weight $\Lambda_{\tau(0)}$
modulo $\delta$. The tensor rule gives it weight
$\Lambda_{\pi(0)}$. Hence $\pi=\tau$, since a length-zero
element is determined by its value at $0$.

Only the untwisted types with nontrivial diagram symmetries require the following observation.
Every length-zero element $\gamma$ acts on each KR crystal by a
bijection intertwining the arrows of color $i$ with those of color
$\gamma(i)$. To see this, pull the quantum KR module back by
$\gamma^{-1}$. On level-zero weights modulo $\delta$, the action
of $\gamma$ is that of a finite Weyl group element. Thus the finite
character is unchanged. Since $\gamma$ preserves the symmetrizers,
relabeling the colors gives a connected upper crystal basis of the pullback.
The comparison preceding Lemma~\ref{lem:duality} gives the required
bijection. It is unique since
the image of the finite top has multiplicity one and the crystal is
connected. Consequently these bijections define a group action.

On tensor products we act on all factors simultaneously. The action
commutes with $R$, by the same uniqueness argument applied to the
tensor of finite tops. Write $\omega_0^\vee=0$ and define
\[ \kappa_\gamma(\nu)=\langle\nu,\omega^\vee_{\gamma^{-1}(0)}\rangle \]
for a finite weight $\nu$. Throughout this section $\operatorname{wt}$
on a KR crystal denotes finite weight.

The following identity extends \cite[Lemma~7.5, (7.2)]{NaoiD}.

\begin{lemma}\label{lem:diagramenergy}
If $R(x\otimes y)=y'\otimes x'$, then
\[ H(\gamma x\otimes\gamma y) =H(x\otimes y)-\kappa_\gamma(\operatorname{wt}(y)-\operatorname{wt}(y')). \]
\end{lemma}

\begin{proof}
Let $I_L,I'_L$ be the indicators that $\widetilde e_i$ acts on the
left before and after the exchange. The change of
$\operatorname{wt}(y)-\operatorname{wt}(y')$ is
$(1-I_L-I'_L)\overline\alpha_i$, where the bar denotes finite projection.
Since the special nodes have mark one,
\[ \kappa_\gamma(\overline\alpha_i) =\delta_{i,\gamma^{-1}(0)}-\delta_{i0}. \]
The local energy rule now gives the same increment on both sides of
the proposed identity. Both sides vanish on the pair of finite tops,
since its image under $\gamma$ is a simultaneous finite Weyl
translate. Connectedness proves the claim.
\end{proof}

\subsection{Exchange of minimal elements}

Set $m_L=\varepsilon^{-1}(L\Lambda_0)$ in $A_L$, and let $m_0$
be the sole element of $A_0$. For a perfect crystal $C$ of level
$\ell$, write $v_C=\varphi^{-1}(\ell\Lambda_0)$.
We need a special case of the exchange of minimal elements considered
in \cite[\S4]{OSS}. Multiplication by a frozen variable gives a
direct proof that allows arbitrary classical multiplicities.

For use below, a tensor product of perfect crystals of level $\ell$
is perfect of the same level. Indeed, for two such crystals the
raising weight of $x\otimes y$ is at least $\varepsilon(x)$ in each
fundamental-weight coordinate.
It has level $\ell$ precisely when $x$ and $y$ are minimal and
$\varphi(x)=\varepsilon(y)$. Then the two string weights are
$\varepsilon(x)$ and $\varphi(y)$, which gives the two
bijections by perfectness. Tensoring the crystal bases gives the module
condition, and the tensor product of simple crystals is simple and hence
connected \cite[Lemmas~4.10--4.11]{Kash}. In particular the associated automorphisms
compose, and the highest weight isomorphism for the product is the
composition of the single-factor isomorphisms.

\begin{lemma}\label{lem:stationary}
Let $C$ be a tensor product of perfect KR crystals of the same
level $\ell\le L$, with identity associated automorphism. Then
\[ R_{A_L,C}(m_L\otimes\tau v_C)=v_C\otimes m_L . \]
\end{lemma}

\begin{proof}
Let $\lambda=\ell\Lambda_0$. Since
$\varepsilon(v_C)=\varphi(v_C)=\lambda$, the perfect crystal
isomorphism $B(\lambda)\otimes C\simeq B(\lambda)$ sends
$u_\lambda\otimes v_C$ to $u_\lambda$. Compose it with the
exchange to obtain the strict isomorphism
\[
 \begin{aligned}
 P\colon B(\lambda)\otimes A_L\otimes C
 &\xrightarrow{\,1\otimes R\,} B(\lambda)\otimes C\otimes A_L\\
 &\xrightarrow{\ \sim\ } B(\lambda)\otimes A_L.
 \end{aligned}
\]

Every vertex of $B(\lambda)\otimes A_L$ raises to $u_\lambda\otimes m_L$.
Indeed, if the left entry admits a raise in color $i$, maximal raising of the tensor in
that color raises the left entry maximally. This strictly decreases the height of the
difference between $\lambda$ and the weight of the left entry. We therefore reach a
vertex $u_\lambda\otimes a$ after finitely many steps. The perfect crystal isomorphism
at level $L$ gives a raising path from $u_{L\Lambda_0}\otimes a$ to
$u_{L\Lambda_0}\otimes m_L$. At each step the current right entry $b$ satisfies
$\varepsilon_i(b)>L\delta_{i0}\geq\ell\delta_{i0}$ in the chosen color. Hence the
same path on the right is available with $u_\lambda$ on the left.

We next construct an injection $j\colon A_{L-\ell}\to A_L$ preserving every
existing arrow and satisfying
\[ \varepsilon(jx)=\varepsilon(x)+\lambda,\qquad \varphi(jx)=\varphi(x)+\tau\lambda,\qquad j(m_{L-\ell})=m_L . \]
In untwisted type multiply by $z^\ell$, where $z$ is the frozen variable
indexed by $0$ in the translated seed for $r$. The string weights follow from
\cite[Theorem~4.24, Lemma~6.1 and proof of Corollary~6.3]{KR}.
Translation in a frozen
coordinate commutes with tropical mutation. In an adapted chart each
arrow adds a fixed vector, so the translation preserves every existing arrow.

In twisted type we make the same shift in the ambient crystal of
Proposition~\ref{prop:twist}. The image of similarity consists precisely
of the ambient vertices of the prescribed width whose opposite $g$-vectors
lie in the scaled lattice \cite[Proposition~4.26]{KR}.
The frozen coordinate at $0$ has multiplier $t_0=1$ \cite[\S2.5]{KR}, so the shift preserves this lattice
and increases the ambient width by $t_r\ell$. It therefore induces $j$.
A twisted arrow of color $i$ consists of $t_i$ ambient arrows, all preserved
by the shift. Dividing the ambient string lengths by $t_i$ gives the formulas
above.

Consider the set of vertices
\[ Z=\{u_\lambda\otimes jx\otimes\tau v_C:x\in A_{L-\ell}\}. \]
The first two entries together have string weights
$\varepsilon(x)$ and $\varphi(x)+\tau\lambda$. The latter is at least
$\varepsilon(\tau v_C)=\tau\lambda$ in every coordinate. Thus every raising
arrow stays in $Z$ and acts there as the corresponding raise on
$x$. In particular the raising weight of this triple is
$\varepsilon(x)$.

The nonempty set $P(Z)$ is closed under raising, so it contains
$u_\lambda\otimes m_L$. This vertex has raising weight
$(L-\ell)\Lambda_0$. Its preimage in $Z$ must therefore have
$x=m_{L-\ell}$, by perfectness or the definition of $A_0$.
Taking the inverse of the second isomorphism defining $P$ proves
the formula.
\end{proof}

\subsection{Adjoining a perfect factor}
We need the insertion formula on every vertex. Compare
\cite[Lemma~7.8]{NaoiD} for finite highest vertices with
$\varepsilon_0(b)\le L$.

\begin{proposition}\label{prop:insert}
Let $A=A_L$, $m=m_L$, and let $B$ be a tensor product of
perfect KR crystals of levels at most $L$. There is a constant
$K_{A,B}$ such that
\[ D_{A\otimes B}(m\otimes\tau b) =D_B(b)-\kappa_\tau(\operatorname{wt}(b))+K_{A,B} \qquad (b\in B). \]
\end{proposition}

\begin{proof}
First suppose $B=C$ is as in Lemma~\ref{lem:stationary}.
Its energy is given by
\[ D_C(b)=H_{C,C}(v_C\otimes b)-H_{C,C}(v_C\otimes u_C). \]
Indeed $R_{C,C}$ is the identity on ordered pairs by connectedness.
Both sides of this formula thus have the same increments on every
raising arrow in $u_{\ell\Lambda_0}\otimes C$. Every vertex of
this subset raises within it to a common highest vertex by the
perfect crystal isomorphism, and both sides vanish at $u_C$.

Write $R_{A,C}(m\otimes\tau b)=T(b)\otimes a_b$. Apply the braid
relation for the affinized exchanges to
$m\otimes\tau v_C\otimes\tau b$, starting with all exponents zero.
By Lemma~\ref{lem:stationary} and the identity of $R_{C,C}$,
comparing the exponents in the first position gives
\[
 \begin{aligned}
 &H_{A,C}(m\otimes\tau b)+H_{C,C}(v_C\otimes T(b))\\
 &\hspace{2em}=H_{C,C}(\tau v_C\otimes\tau b)+H_{A,C}(m\otimes\tau v_C).
 \end{aligned}
\]
On the left the variable terms are those of
$D_{A\otimes C}(m\otimes\tau b)$.
On the right Lemma~\ref{lem:diagramenergy} gives
$H_{C,C}(v_C\otimes b)-\kappa_\tau(\operatorname{wt}(b))$
for the first summand, since $\operatorname{wt}(v_C)=0$.
This proves the assertion for $C$.

Next let $B$ be a single perfect factor and $d$ the order of
its associated permutation. The tensor $C=B^{\otimes d}$ is
perfect of the same level and has identity associated permutation
by the tensor rule above. See also \cite[Proposition~2.8]{OSS}. Apply the preceding case to $b^{\otimes d}$.
Since $R_{B,B}$ is the identity, moving each copy separately to the
front gives
\[
 \begin{aligned}
 D_C(b^{\otimes d})
 &=dD_B(b)+\tbinom d2 H_{B,B}(b\otimes b),\\
 D_{A\otimes C}(m\otimes(\tau b)^{\otimes d})
 &=dD_{A\otimes B}(m\otimes\tau b)-(d-1)D_A(m)\\
 &\quad+\tbinom d2 H_{B,B}(\tau b\otimes\tau b).
 \end{aligned}
\]
The two local energies agree by Lemma~\ref{lem:diagramenergy}.
Subtracting and dividing by $d$ proves the single-factor case.

Finally, move each factor of $b$ separately to the front.
Suppose its weight changes from $\nu$ to $\eta$ during this
move. On applying $\tau$, Lemma~\ref{lem:diagramenergy} changes
the sum of the local energies along the move by
$-\kappa_\tau(\nu-\eta)$, by telescoping. The exchange with $m$
and the intrinsic energy of the moving factor together contribute
a further change of $-\kappa_\tau(\eta)$ up to a constant, by the
single-factor case. Summing over the factors gives the assertion.
\end{proof}

\subsection{The generalized Demazure crystal}

Let $X=B_1\otimes\cdots\otimes B_p$, with
$B_j=B^{r_j,c_{r_j}L_j}$ and $L_1\ge\cdots\ge L_p>0$.
From here through Section~\ref{sec:fusion}, subscripts on $\mu,w,\tau$ index
the ordered factors. Thus the triple at position $j$ is the one defined in
Section~\ref{sec:modules} for node $r_j$. Set $L_{p+1}=0$ and write
\[ d_j=L_j-L_{j+1},\qquad \mu_j=c_{r_j}w_0\omega_{r_j},\qquad t_{\mu_j}=w_j\tau_j,\qquad \Gamma_j=\tau_1\cdots\tau_j . \]
For a length-zero element $\gamma$, write $\gamma\xi$ for the weight
obtained by permuting the fundamental weights in a degree-zero highest
weight $\xi$. The color relabeling
$\gamma\colon B(\xi)\to B(\gamma\xi)$ sends highest vertex to highest
vertex. On these crystals $\operatorname{wt}$ denotes full affine weight.

\begin{theorem}\label{thm:mixed}
There is a strict embedding of crystals with weights modulo $\delta$
\[ \Psi_X\colon B(L_1\Lambda_0)\otimes X \longrightarrow \bigotimes_{j=1}^p B(d_j\Lambda_{\Gamma_j(0)}). \]
Write $\Psi=\Psi_X$ when the factors are understood and
$S_X=\Psi_X(u_{L_1\Lambda_0}\otimes X)$. With
$Y=B_2\otimes\cdots\otimes B_p$, one has
\[ S_X=\mathcal F_{w_1} \bigl(u_{d_1\Lambda_{\tau_1(0)}}\otimes\tau_1 S_Y\bigr), \]
where the empty tensor is trivial.
For $x\in X$, set
$a_X(x)=\deg_\delta\operatorname{wt}(\Psi_X(u_{L_1\Lambda_0}\otimes x))$.
Then
\[ a_X(x)-a_X(u_X)=-D_X(x). \]
\end{theorem}

\begin{proof}
We use the construction of \cite[Proposition~5.16 and
Remark~5.17]{NaoiD}, giving the argument for the present types.
Write $A=B_1$, $L=L_1$, $w=w_1$, $\tau=\tau_1$,
$m=m_L$. First apply the perfect crystal isomorphism
$B(L\Lambda_0)\otimes A\simeq B(L\Lambda_{\tau(0)})$.
Relabel all colors by $\tau^{-1}$, including those on $Y$.
Embed $B(L\Lambda_0)$ as the highest component of
$B(d_1\Lambda_0)\otimes B(L_2\Lambda_0)$, then apply the
recursive embedding for $Y$ to $B(L_2\Lambda_0)\otimes Y$.
Finally restore the colors by $\tau$.
For $p=1$ we use just the perfect crystal isomorphism.
Each step preserves all arrows with the specified relabeling.
In particular, for $p>1$ we have
\begin{equation}\label{eq:mixsplit}
 \Psi_X(u_{L\Lambda_0}\otimes m\otimes\tau y)
 =u_{d_1\Lambda_{\tau(0)}}\otimes
   \tau\Psi_Y(u_{L_2\Lambda_0}\otimes y).
\end{equation}

By Theorem~\ref{thm:single} or Proposition~\ref{prop:twist} the first isomorphism sends
$u_{L\Lambda_0}\otimes A$ onto
$\mathcal F_w\{u_{L\Lambda_{\tau(0)}}\}$.
For any subset $S$ of a crystal, we have
\[ \mathcal F_i(S\otimes Y)=(\mathcal F_i S)\otimes Y . \]
In fact, suppose $x\otimes Y$ is contained in the left hand side
and $\widetilde f_i x$ exists. For $y\in Y$ set
$k=\max(0,\varepsilon_i(y)-\varphi_i(x)+1)$.
Then $k\le\varepsilon_i(y)$ and
\[ \widetilde f_i^{\,k+1}(x\otimes\widetilde e_i^{\,k}y) =\widetilde f_i x\otimes y \]
by the tensor rule. This proves the reverse inclusion by induction.
The forward inclusion follows from the same rule. Applying this
identity successively to the letters of $w$ proves the recursion
for $S_X$.

Finally, $a_X+D_X$ is constant along every raising arrow in
$u_{L\Lambda_0}\otimes X$, by Lemma~\ref{lem:increment}.
All raises stay in this subset, and every vertex reaches a highest
one since the target is a tensor of highest weight crystals.
For $p=1$ there is only one highest vertex. For $p>1$ every
highest vertex begins with $u_{L\Lambda_0}\otimes m$, since
this prefix must itself be highest.

For any two vertices $y,y'\in Y$, equation~\eqref{eq:mixsplit}
gives
\[
 \begin{aligned}
 a_X(m\otimes\tau y)-a_X(m\otimes\tau y')
 &=a_Y(y)-a_Y(y')\\
 &\quad+\kappa_\tau(\operatorname{wt}(y)-\operatorname{wt}(y')).
 \end{aligned}
\]
Indeed, in each highest weight factor the difference of two
weights is an integral sum of simple roots. Under $\tau$ the
change of its $\delta$-coordinate is $\kappa_\tau$ of the
finite part, as is seen on each simple root. This calculation
in the individual factors applies even when the two tensors lie in
different components. Proposition~\ref{prop:insert} cancels the
last term. Induction on $p$ therefore makes $a_X+D_X$ constant
on all highest vertices, hence on $X$. This proves the degree
formula since $D_X(u_X)=0$.
\end{proof}

\section{Fusion products at perfect widths}\label{sec:fusion}

Suppose that all the levels $L_j=s_j/c_{r_j}$ are integral, with $c_r=1$ in the two twisted types.
Order the factors so that $L_1\geq\cdots\geq L_p>0$, and write
$d_j=L_j-L_{j+1}$, where $L_{p+1}=0$.
As in Section~\ref{sec:mixed} we index the translations by the ordered factors.
We distribute each width $s_k$ into parts $c_{r_k}d_j$ for $j\geq k$.
If $L_j=L_{j+1}$, the corresponding part is zero and contributes a trivial module.
This gives a map from the fusion product to a tensor product of Demazure modules.
To prove injectivity we construct a family of matrix coefficients on its image.
In Section~\ref{sec:widths} we use their leading monomials to pass to arbitrary widths.

\subsection{The map to a tensor product of Demazure modules}

Keep the translations $t_{\mu_j}=w_j\tau_j$ and permutations
$\Gamma_j=\tau_1\cdots\tau_j$ of Theorem~\ref{thm:mixed}, and set $\Gamma_0=1$.
Choose a reduced expression for each $w_j$, apply $\Gamma_{j-1}$ to its letters, and
concatenate the resulting words in order.
Denote the letters by $i_1,\ldots,i_N$ and the last position contributed by $w_j$ by $k_j$.
The concatenation is reduced since the translations lie in a common closed Weyl chamber and their lengths add.
With $w_{\leq 0}=1$ and $w_{\leq a}=s_{i_1}\cdots s_{i_a}$ we have
\[ t_{\mu_1+\cdots+\mu_j}=w_{\leq k_j}\Gamma_j . \]
At the end of the $j$-th word the recursion for $\Psi$ separates a highest weight
factor of weight $d_j\Lambda_{\Gamma_j(0)}$. We place this factor at $k_j$
and insert trivial factors at the other positions. Thus
\[ \lambda_{k_j}=d_j\Lambda_{\Gamma_j(0)},\qquad \lambda_a=0\quad\text{if }a\notin\{k_1,\ldots,k_p\}. \]

Abbreviate $K_{r_k,h}(a^{(k)})$ to $K_k(h)$. In twisted type this means that we translate the
module on the simply laced cover before restriction to the twisted current algebra. Take
$K_k(0)=\mathbb C$. Consider
\[ T=\bigotimes_{k=1}^p K_k(s_k),\qquad T_j=\bigotimes_{k=1}^j K_k(c_{r_k}d_j). \]
Give $T$ and each $T_j$ the cyclic filtration by total current degree, and give
$\bigotimes_j T_j$ the tensor product filtration.

\begin{lemma}\label{lem:prefix-map}
There is a graded homomorphism of current modules
\[ \iota_{\mathbf s}\colon V_{\mathbf s}\longrightarrow \bigotimes_{j=1}^p D_{w_{\leq k_j}}(\lambda_{k_j}) \ \subseteq\ \bigotimes_{a=1}^N V(\lambda_a). \]
With the extremal generators placed in degree zero, it sends
$v_{\mathbf s}^-=\dot w_0v_{\mathbf s}$ to
\[ v^-=\bigotimes_{a=1}^N\dot w_{\leq a} u_{\lambda_a}. \]
Here $v_{\mathbf s}$ is the cyclic vector of the fusion product.
\end{lemma}

\begin{proof}
At the $k$-th support we have $s_k=\sum_{j\geq k}c_{r_k}d_j$.
Before translation send the cyclic generator of the module of width $s_k$ to the tensor of
the generators of widths $c_{r_k}d_j$, $j\geq k$.
Indeed, the positive root currents, the positive Cartan modes, the finite simple lowerings at
the other nodes and the first mode of the lowering at $r_k$ annihilate this tensor. The
finite highest weights add, and the simple lowering at $r_k$ kills the tensor in power
$s_k+1$ by the multinomial formula. These are the defining relations of the restricted KR
module. In twisted type the same construction applies to the chosen node on the cover.
Translation and, where appropriate, restriction now give the desired homomorphisms at each support.
Tensoring them and permuting factors gives a homomorphism
$T\to\bigotimes_j T_j$.
It is filtered since it carries the cyclic generator to the tensor of the cyclic generators
and the coproduct of a homogeneous current preserves total degree.

For $d_j>0$ the equal-level fusion theorem gives
\[ \operatorname{gr} T_j\simeq D_{w_{\leq k_j}}(\lambda_{k_j}) . \]
In untwisted type we apply \cite[Theorem~4 and Corollary~5]{FL} to the sum of coweights
$\sum_{k\leq j}\omega_{r_k}^\vee$ at level $d_j$.
The translation in \cite[(10)]{FL} is by the image of this sum under $w_0$, identified with
$\sum_{k\leq j}\mu_k$ by the invariant form.
In twisted type use \cite[Theorem~7]{KV} with level $d_j$, weights $\omega_{r_k}$ for
$k\leq j$, and residual weight zero. The covering factors are the Demazure modules of
\cite[Theorem~4]{FL} at the chosen lifts of the nodes. The residual module is trivial and the
extra dominance condition for $E_6^{(2)}$ reduces to dominance of $d_j\Lambda_0$. Here
$w_0=-1$, so the translation is by $-\sum_{k\leq j}\omega_{r_k}$.

These isomorphisms identify the finite highest cyclic lines. They preserve the grading since
the generators have degree zero and the modes act homogeneously. The finite longest element
takes each such line to the extremal line of finite weight $d_j\sum_{k\leq j}\mu_k$. Thus,
after normalizing the maps on these lines, the associated graded of the filtered homomorphism
takes $v_{\mathbf s}^-$ to $v^-$. The omitted positions contribute trivial tensor factors.
\end{proof}

Passing to the associated graded need not preserve injectivity. To determine the
rank of $\iota_{\mathbf s}$, we evaluate matrix coefficients on its image.

\subsection{Root subgroups and string parameters}

Use the representatives of Section~\ref{sec:single}, taking the products in the chosen word.
For $1\leq a\leq N$ set
\[ \beta_a=w_{\leq a-1}\alpha_{i_a},\qquad E_{\beta_a}=\operatorname{Ad}(\dot w_{\leq a-1})E_{i_a},\qquad Q(z)=\prod_{a=1}^N\exp(z_a E_{\beta_a}), \]
with the factors in increasing order. The $\beta_a$ are positive real roots. Thus the
$E_{\beta_a}$ belong to the current algebra in both realizations. Their finite weights are
nonzero, so the exponentials act polynomially on finite-dimensional weight modules. For
$f\in V_{\mathbf s}^*$ define
\[ \mathcal E_{\mathbf s}(f)= f\bigl(Q(z)v_{\mathbf s}^-\bigr) \in\mathbb C[z_1,\ldots,z_N]. \]
For fixed words the product $Q(z)$ depends only on the ordered nodes. In particular this
evaluation makes sense for other widths at the same nodes.

If $a>k$, the root $w_{\leq k}^{-1}\beta_a$ is positive by reducedness. Hence
$\exp(z_aE_{\beta_a})$ fixes $\dot w_{\leq k} u_{\lambda_k}$. Moving the remaining
representatives through the exponentials gives
\begin{equation}\label{eq:prefix-polynomial}
 Q(z)v^-=\bigotimes_{k=1}^N
 q_{i_1}(z_1)\cdots q_{i_k}(z_k)u_{\lambda_k}.
\end{equation}

For the crystal $B=\bigotimes_{j=1}^p B^{r_j,s_j}$ use the map $\Psi=\Psi_B$ of
Theorem~\ref{thm:mixed}, inserting $B(0)$ at the trivial positions. For $b\in B$ start at
$b^{(1)}=\Psi(u_{L_1\Lambda_0}\otimes b)$.
We define the \emph{generalized opposite string parameters} $P_{\mathbf s}(b)=(P_1,\ldots,P_N)$ by
\begin{equation}\label{eq:prefix-extraction}
 P_a=\varphi_{i_a}(b^{(a)}),\qquad
 \widetilde e_{i_a}^{\max}b^{(a)}
   =u_{\lambda_a}\otimes b^{(a+1)} .
\end{equation}
Here $b^{(a)}\in\bigotimes_{k=a}^N B(\lambda_k)$, and the empty tensor has one vertex of weight zero.

\begin{lemma}\label{lem:prefix-extraction}
The recursion \eqref{eq:prefix-extraction} is well defined and $P_{\mathbf s}$ is injective.
In the full affine weight lattice,
\[ \operatorname{wt}(b^{(1)})=\operatorname{wt}(v^-)+\sum_{a=1}^N P_a\beta_a . \]
\end{lemma}

\begin{proof}
During the first word we may perform the raises before applying $\Psi$, since $\Psi$
is a strict embedding. Write the tensor as $x\otimes y$, where $x$ consists of the
highest vertex on the left and the first KR factor. For any color $i$, the tensor rule gives
\[ \widetilde e_i^{\max}(x\otimes y) =\widetilde e_i^{\max}x\otimes \widetilde e_i^{\max\{0,\varepsilon_i(y)-\varphi_i(x)\}}y . \]
Thus the tensor $x$ follows its own successive maximal raises. By the one-factor Demazure
identification of Theorem~\ref{thm:single} or Proposition~\ref{prop:twist}, these reach the
highest vertex at the end of the word. Indeed, if a Demazure word begins with $i$, maximal
raising in color $i$ takes its crystal into the crystal for the remaining word, by Demazure
recursion and stability under raising.

Let $y'$ denote the remaining KR tensor at that point. The defining recursion for $\Psi$
gives the highest factor $u_{\lambda_{k_1}}$ followed, when $p>1$, by the
$\tau_1$-translate of the recursive image of
$u_{L_2\Lambda_0}\otimes\tau_1^{-1}y'$.
All earlier positions had weight zero. Iterating with colors relabeled by $\Gamma_{j-1}$
proves the required factorizations, including when $d_j=0$.

Reading backwards, we recover $b^{(a)}$ from $u_{\lambda_a}\otimes b^{(a+1)}$ by lowering
in color $i_a$ exactly
$\varphi_{i_a}(u_{\lambda_a}\otimes b^{(a+1)})-P_a$ times. Since $\Psi$ is injective, this
recovers $b$. The reflection of the highest member of a string is its lowest member, so
\[ \operatorname{wt}(b^{(a)})= s_{i_a}\bigl(\lambda_a+\operatorname{wt}(b^{(a+1)})\bigr)+P_a\alpha_{i_a}. \]
Iteration gives the formula since $\sum_a w_{\leq a}\lambda_a=\operatorname{wt}(v^-)$.
\end{proof}

\subsection{Leading monomials of matrix coefficients}

We need the affine analogue of the leading term calculation for generalized string parameters
in \cite[Theorem~8.2]{Fujita}. We work in the ambient tensor product of integrable highest
weight modules.

Write $G(c)$ for its lower global basis, and use the coproduct of \cite[(7.1)]{Kash},
\[ \Delta(E_i)=E_i\otimes K_i^{-1}+1\otimes E_i,\qquad \Delta(F_i)=F_i\otimes 1+K_i\otimes F_i . \]
With quantum parameter $v$ the crystal is taken at $v=0$.
For symmetrizable Kac--Moody algebras the tensor basis is given by
\cite[Theorems~2.7 and~2.9]{BW}, reversing the tensor order and taking the parameter there to
be $v^{-1}$. For a first factor of highest weight $\lambda$ and any vertex $c$ of the
remaining tensor,
\begin{equation}\label{eq:pure-global}
 G(u_\lambda\otimes c)=u_\lambda\otimes G(c).
\end{equation}
Indeed, after reversal $u_\lambda$ is the rightmost factor. Every nonconstant term
of the quasi-$R$-matrix acts on it by an operator of positive root degree and thus
annihilates it \cite[Remark~2.1]{BW}. Hence the right hand side is bar invariant and
has the prescribed crystal residue.

Specialize at $v=1$ and let $G_c^\vee$ be the coefficient functional dual to $G(c)$,
extended by zero off its weight space.

\begin{lemma}\label{lem:top-string-term}
Let $c$ be a vertex of this tensor product crystal. Write $P=\varphi_i(c)$ and
$c_+=\widetilde e_i^{\max}c$. Then the polynomial in $z$ with coefficients in the
restricted dual given by $G_c^\vee\circ q_i(z)$ has degree $P$, with leading coefficient
$\pm G_{c_+}^\vee$.
\end{lemma}

\begin{proof}
By the triangular action on the lower global basis
\cite[\S2.4, property~(iii) following Definition~2.3]{Kash},
the term of $E_iG(x)$ indexed by $\widetilde e_i x$, when defined, has coefficient
$1+\varphi_i(x)$ at $v=1$. All other terms have $\varphi_i$ strictly greater than
$1+\varphi_i(x)$. The analogous rule for $F_i$ uses $\varepsilon_i$. By transposing and
iterating we obtain
\[ G_c^\vee E_i^{(P)}=G_{c_-}^\vee,\qquad G_c^\vee E_i^{(j)}=0\quad(j>P),\qquad c_-=\widetilde f_i^P c. \]
Indeed every step decreases $\varphi_i$ by at least one and only the distinguished term
decreases it by exactly one. The product of the distinguished coefficients is $P!$.

Let $n$ be the length of this string. Then $G_{c_-}^\vee E_i=0$, and the transposed lowering formula gives
$G_{c_-}^\vee F_i^{(n)}=G_{c_+}^\vee$, with higher powers zero.
The functional $G_{c_-}^\vee\dot s_i$ is supported on the weight of $c_+$.
In the product $\exp(E_i)\exp(-F_i)\exp(E_i)$ the first exponential acts trivially on
$G_{c_-}^\vee$. To carry the weight of $c_+$ to that of $c_-$, the middle exponential
must contribute degree $n$ and the last one degree zero. Thus
$G_{c_-}^\vee\dot s_i=(-1)^nG_{c_+}^\vee$. This proves the assertion.
\end{proof}

\begin{theorem}\label{thm:fusion}
At perfect widths the map $\iota_{\mathbf s}$ is injective. The functionals
$G_{b^{(1)}}^\vee\circ\iota_{\mathbf s}$, for $b\in B$, form a basis of $V_{\mathbf s}^*$.
Their evaluations under $\mathcal E_{\mathbf s}$ have distinct leading exponents
$P_{\mathbf s}(b)$ in lexicographic order with $z_1$ first. In particular
$\mathcal E_{\mathbf s}$ is injective and
\[ \operatorname{ch}_t V_{\mathbf s} =\sum_{b\in B}t^{-D_B(b)}e^{\operatorname{wt}(b)} . \]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:prefix-map} we evaluate the ambient functional on
\eqref{eq:prefix-polynomial}. Factor out the diagonal action of $q_{i_1}(z_1)$.
By Lemma~\ref{lem:top-string-term} all powers above $P_1$ vanish and the coefficient of
$z_1^{P_1}$ is, up to sign, the functional indexed by $u_{\lambda_1}\otimes b^{(2)}$
applied to $u_{\lambda_1}$ tensored with the remaining product. By \eqref{eq:pure-global}
its restriction to this subspace is the coefficient functional $G_{b^{(2)}}^\vee$ on the
remaining tensor. Repeating the argument gives leading exponent $P_{\mathbf s}(b)$ and
coefficient $\pm1$.

Lemma~\ref{lem:prefix-extraction} shows that the leading exponents are distinct.
The restrictions of the $|B|$ coefficient functionals to the image of
$\iota_{\mathbf s}$ are therefore linearly independent. Since the source has dimension
$|B|$ by \eqref{eq:dimension}, $\iota_{\mathbf s}$ is injective and the pullbacks
form a basis. Their polynomial evaluations are linearly independent by the same argument,
so $\mathcal E_{\mathbf s}$ is injective as well.

Finally, the functional indexed by $b^{(1)}$ is supported on finite weight
$\operatorname{wt}(b)$ and current degree
\[ \deg_\delta\bigl(\operatorname{wt}(b^{(1)})-\operatorname{wt}(v^-)\bigr) =\sum_{a=1}^N P_a\deg_\delta(\beta_a). \]
Indeed the boundary weight has zero finite part and every current acts by its mode degree
relative to $v^-$. For the tensor $u_B$ of the finite tops this degree is zero, since its
functional is nonzero on the unique line of maximal finite weight, spanned by
$v_{\mathbf s}$. Theorem~\ref{thm:mixed} identifies the difference from this degree with
$D_B(u_B)-D_B(b)=-D_B(b)$. Counting the basis by its supporting weights and degrees proves
the character formula.
\end{proof}

\subsection{Divisibility for a single factor}
We use divisibility of string parameters twice, first to compare
intrinsic energies and then to recover the character at arbitrary
widths. In types $F_4^{(1)}$ and $G_2^{(1)}$ we have $w_0=-1$ and
$w_r=t_{-c_r\omega_r}$. Choose a reduced word for this translation
beginning with $r$, as in \cite[\S2.1]{KR}. We use this word both for
the origin seed and for the opposite string parameters $P_{ms}(\beta)$
of $u_{L\Lambda_0}\otimes\beta$ at width $ms=c_rL$.

\begin{lemma}\label{lem:one-congruence}
Let $m,s$ be positive integers with $c_r\mid ms$, and let $N$ be the length of the
chosen word. For $\beta\in B^{r,ms}$,
\[ P_{ms}(\beta)\in m\mathbb Z^N\quad\Longleftrightarrow\quad \beta\in S_m(B^{r,s}). \]
\end{lemma}

\begin{proof}
We compute the leading exponents in word coordinates from the opposite
$g$-vectors. The origin seed of Section~\ref{sec:initial} has coordinates $\zeta$ and
$x_k^0=\zeta^{\nu_k^0}\Delta_k$, where $\Delta_k$ is the highest minor for the prefix ending at
$k$. In Cartan degree $ms$ we trivialize on the Schubert cell by $\zeta^{ms}$
as in \cite[\S3.1]{Schubert} and \cite[\S2.1]{KR}. This agrees up to a scalar with
trivialization by the extremal coefficient in $D_{w_r}(L\Lambda_0)^*$. Indeed, their
ratio is an invertible regular function on an affine space and hence constant. The
extremal coefficient is constant on
$Q(z)\dot w_r u_{L\Lambda_0}$.

For this calculation we write $g$-vectors as columns. Define the upper unitriangular matrix
\[
 T_{jk}=\begin{cases}
  1 & j\leq k\ \text{and }i_j=i_k,\\
  0 & \text{otherwise}.
 \end{cases}
\]
The leading exponent of $\Delta_k$ is $T_{\bullet k}$.
Indeed, as in \eqref{eq:prefix-polynomial}, the minor is the highest coefficient of
$q_{i_1}(z_1)\cdots q_{i_k}(z_k)u_{\Lambda_{i_k}}$.
On composing the highest functional with $q_i(z)$, the leading coefficient is the same
functional up to sign, in degree $\delta_{i,i_k}$. This follows from the simple string
through $u_{\Lambda_{i_k}}$, of length zero or one. Taking these coefficients in order
proves the assertion.

For a mutable position $k$, let $k^+$ be its successor and let $B_k$ be the
corresponding exchange row restricted to the word variables. Formula~(1.3) of \cite{KR} gives
\[ T B_k^{\mathsf T}=-e_k-e_{k^+} -\sum_{k<j<k^+}a_{i_j,i_k}e_j , \]
where $e_j$ are the coordinate vectors. Indeed, each component sums the entries on a suffix
of occurrences of the same letter. For a letter other than $i_k$ the two contributions
cancel before the interval and the sum is $-a_{i_j,i_k}$ inside it. The contributions at the
letter $i_k$ give the first two terms. A nonzero nonnegative combination of these columns is
lexicographically negative, by its earliest participating position.

For an origin theta function with opposite $g$-vector $g=(g_x,g_\zeta)$,
the other exponents on the word variables are $g_x+B_{\rm word}^{\mathsf T}n$
with $n\geq0$, $n\ne0$. Leading exponents add under multiplication of
nonzero rational functions, so the inequality above gives $Tg_x$ as the
leading exponent. Thus we recover the Cartan degree and leading exponent by
\[ g\longmapsto \big((\nu^0)^{\mathsf T}g_x+g_\zeta,\ Tg_x\big). \]
This map has an integral inverse. In Cartan degree $ms$, the leading
exponent is divisible by $m$ if and only if $g$ is divisible by $m$.
In that case $g/m$ is the opposite $g$-vector of a regular theta function
of degree $s$, since these vectors are the lattice points of a homogeneous
cone \cite[Proposition~3.11]{KR}.

Since $\varsigma=1$, the cell and the module use the same translation.
By \eqref{eq:prefix-polynomial} and Theorem~\ref{thm:single}, the
leading exponent for $g=J_{ms}(\beta)$ is therefore
\[ P_{ms}(\beta)=T\bigl(J_{ms}(\beta)\bigr)_x . \]
Since $J_s$ is bijective and $J_{ms}S_m=mJ_s$, divisibility of
$J_{ms}(\beta)$ by $m$ is equivalent to $\beta\in S_m(B^{r,s})$.
\end{proof}

\section{Intrinsic energy at arbitrary widths}\label{sec:intrinsic}

Let $B_s=B^{r,s}$ be of untwisted exceptional type, set $c=c_r$ and write
$L=\lceil s/c\rceil$. We denote the vertex of weight $s\omega_r$
by $u_s$. For a reference element $v\in B_s$, so that
$\varphi(v)=L\Lambda_0$, write
\[ D_{s,v}(b)=H(v\otimes b)-H(v\otimes u_s). \]
The uniqueness conjecture recorded in \cite[paragraph preceding (3.8)]{HKOTT}
and \cite[(2.10)]{OSSv} holds at perfect widths. At arbitrary widths
Proposition~\ref{prop:pure-strings} gives precisely the two exceptions below.

\begin{theorem}\label{thm:scaleD}
In untwisted exceptional type a reference element exists for every $B^{r,s}$.
There are exactly two references for $B^{3,s}$ in $F_4^{(1)}$ with odd $s\ge3$
and for $B^{1,s}$ in $G_2^{(1)}$ with $s\equiv1\pmod3$, $s\ge4$.
In all other cases the reference is unique.

The normalized energy $D_{s,v}$ is independent of $v$. Write $D_s$ for
this common value. For any tensor product $B$ of such crystals and any
positive integer $m$,
\[ D_{mB}(S_m b)=mD_B(b), \]
where $mB$ denotes the tensor product with widths multiplied by $m$
and $S_m$ acts factor by factor.
\end{theorem}

\subsection{Reduction to the highest vertices}\label{subsec:reduction}

At a perfect width the reference is unique, and its image under
$S_m$ is the reference at width $ms$. The theorem for one such
factor follows from Lemma~\ref{lem:scaleH}. For arbitrary $s$ the
width $cs$ is perfect of level $s$. We compare $D_{s,v}$ with
$D_s^*(b)=c^{-1}D_{cs}(S_c b)$.
The lowering string weight of $S_cv$ is $cL\Lambda_0$, whereas a
reference in $B_{cs}$ has lowering string weight $s\Lambda_0$.
These differ whenever $c\nmid s$.

Consider the subgraph $u_{L\Lambda_0}\otimes B_s$. Its raising arrows
are all finite raises and the raises of color zero with
$\varepsilon_0(b)>L$. The highest vertices of this subgraph
correspond to the set
\[ \mathcal A_s=\{b\in B_s\mid \varepsilon(b)=L\Lambda_0\}, \]
by the minimum level formula \cite[Corollary~6.3]{KR}.
Each of these raises in
$v\otimes b$ acts on the right. Hence the change in $D_{s,v}$ is
zero for finite colors and $-1$ for color zero. The same is true
of $D_s^*$ by similarity. Indeed, in color zero the last of the $c$ raises in
$B_{cs}$ starts with raising length $c\varepsilon_0(b)-(c-1)\ge cL+1>s$.

Every vertex of $B_s$ reaches $\mathcal A_s$ by these raises. To see this,
let $\rho^\vee$ be the sum of the finite fundamental coweights and
$\theta$ the highest root. The function
\[ \langle \operatorname{wt}(b),\rho^\vee\rangle -(1+\operatorname{ht}\theta)D_s^*(b) \]
increases by one at each step, and $B_s$ is finite.
Thus it suffices to show that $D_{s,v}-D_s^*$ is constant on
$\mathcal A_s$. Its value on the entire crystal will then be zero
by evaluation at $u_s$.

\subsection{Primitive theta functions}

Suppose $c\nmid s$. Thus $r$ is short in type $F_4$ or $G_2$, and
$c=2$ or $3$, respectively. We will reduce the calculation of $\mathcal A_s$
to Cartan degree $cL-s$, which is at most two. Let $b_i$ be the
frozen section of color $i$ in the translated seed, and write
$z=b_0$. We identify a crystal vertex with its regular theta
function. Each such function has a unique
expression $b^{\mathbf q}\chi$, where $b^{\mathbf q}=\prod_{i\in I}b_i^{q_i}$,
$q_i\geq0$, and $\chi$ is a \emph{primitive theta function}, that is, one of order
zero along every frozen divisor \cite[\S6.1]{KR}. In this section $\deg$ denotes
Cartan degree. Both types have trivial associated permutation. Hence $b_i$ has
finite weight zero and Cartan degree $ck_i$, and multiplication
by $b_i$ adds $\Lambda_i$ to each of $\varepsilon$ and
$\varphi$. For a vertex $x$ write
$\ell(x)=\varepsilon(x)(\mathbf c)=\varphi(x)(\mathbf c)$.

Let $U$ be the set of mutable positions. Write $g(x)$ and $g^{\rm op}(x)$
for the ordinary and opposite $g$-vectors of $x$, respectively.
By \cite[\S6.1]{KR}, for each $p\in\mathbb Z^U$ there is a unique
primitive theta function $\chi_p$ with $g^{\rm op}(\chi_p)|_U=p$.
Let $\mathsf T_{\rm g}$ be the \emph{tropical Donaldson--Thomas transformation}
on $\mathbb Z^U$ in the convention of that section. Define
$\chi_p^\star=\chi_{\mathsf T_{\rm g}(p)}$.
The degree formula of \cite[Theorem~6.2]{KR} has the following refinement.

\begin{lemma}\label{lem:primitive-strings}
The bijection $x\mapsto x^\star$ of primitive theta functions satisfies
\[ \varphi(x^\star)=\varepsilon(x),\qquad \varepsilon(x^\star)=\varphi(x),\qquad \deg x^\star=c\ell(x)-\deg x . \]
\end{lemma}

\begin{proof}
We recover the degree identity of \cite[(6.2)]{KR} and the individual
string lengths from the same equality of exponents. Write $\mathsf B$
for the exchange matrix of the opposite seed
and $f_{-p}$ for the greatest exponent of the principal $F$-polynomial
of $\chi_p$ in this seed. By \cite[Proposition~1.6]{Theta} and the definition
of $\mathsf T_{\rm g}$ in \cite[\S6.1]{KR}, we have
\[ -g(\chi_p)|_U=-p+f_{-p}\mathsf B_{U,U}=\mathsf T_{\rm g}^{-1}(p). \]
Thus $g^{\rm op}(x)+g(x^\star)$ is supported on the frozen positions.
It is unchanged by mutation, since negation intertwines the two tropical
mutation rules and frozen translations commute with mutation.

We claim that
\begin{equation}\label{eq:star}
 g^{\rm op}(x)+g(x^\star)=\sum_{i\in I}\varphi_i(x)e_{b_i},
\end{equation}
where $e_{b_i}$ is the coordinate vector at $b_i$.
In a chart adapted to the lowering operator of color $i$, the opposite
$b_i$-coordinate of $x$ is $\varphi_i(x)$
\cite[Theorems~4.13 and~4.24]{KR}. The ordinary coordinate of $x^\star$
is its least exponent of $b_i$, since the ordinary $b_i$-column is
nonpositive. This exponent is zero by primitivity, proving \eqref{eq:star}.

Applying the Cartan grading to \eqref{eq:star} gives
$\deg x+\deg x^\star=c\sum_i k_i\varphi_i(x)=c\ell(x)$.
Applying the weight grading gives
$\operatorname{wt}(x^\star)=-\operatorname{wt}(x)$.
In a raising chart the signs reverse. The opposite coordinate of $x$
vanishes and the ordinary coordinate of $x^\star$ is its greatest exponent
of $b_i$, hence $\varepsilon_i(x^\star)$ by the adapted derivative formula.
Thus $\varepsilon(x^\star)=\varphi(x)$. The identity
$\varphi-\varepsilon=\operatorname{wt}$ gives $\varphi(x^\star)=\varepsilon(x)$.
\end{proof}

\subsection{Classification at the minimum level}

Call $a=cL-s$ the \emph{defect} of the width $s$, so $0<a<c$.
Since the frozen variables have degree at least $c$, every theta function
of degree $a$ is primitive.
Let $V_{\mathfrak g}(\lambda)$ here denote the finite simple module of highest
weight $\lambda$. The summands of $(R_r)_a$ are listed by
their highest weights below. Each occurs once. We write
$h=\langle h_\theta,\lambda\rangle$, with $h_\theta$ the coroot
of the highest root.
\[
\begin{array}{cccl}
(\mathfrak g,r)&a&(\lambda,h)&ch-a\\ \hline
(F_4,3)&1&(\omega_4,1),(\omega_3,2)&1,3\\
(F_4,4)&1&(\omega_4,1)&1\\
(G_2,1)&1&(\omega_1,1)&2\\
(G_2,1)&2&(\omega_1,1),(2\omega_1,2)&1,4
\end{array}
\]
To verify the table, let the highest short root be $\eta$, so $\eta=\omega_4$ in $F_4$ and
$\eta=\omega_1$ in $G_2$. In $K_{r,a}$ the simple summand of
highest weight $\lambda_0=a\omega_r$ has current degree zero. The only other
summand, when $\lambda_0\ne\eta$, is $V_{\mathfrak g}(\eta)$
in degree one.

Since $w_0=-1$, finite duality preserves these highest weights. To prove the decomposition,
observe that the dominant weights below or equal to $\lambda_0$ are
$\eta,0$ if $\lambda_0=\eta$, and $\lambda_0,\theta,\eta,0$
otherwise, as one sees from the inverse Cartan matrices.
The defining relations imply that the weight $\lambda_0$ occurs
only in degree zero. Each degree $j+1$ is the image of the tensor
product of $\mathfrak g$ with degree $j$ under the action of
$\mathfrak g\otimes u$, since the current algebra is generated in
degrees zero and one. In particular a trivial summand requires an
adjoint summand in the preceding degree. This settles $\lambda_0=\eta$.

For the other two cases, a homomorphism
$\mathfrak g\otimes V_{\mathfrak g}(\xi)\to V_{\mathfrak g}(\nu)$
is determined by its restriction to
$\mathfrak g_{\nu-\xi}\otimes v_\xi$, where $v_\xi$ is a
highest vector and $\mathfrak g_0$ denotes the Cartan subalgebra.
Indeed, $\mathfrak g\otimes v_\xi$ generates under diagonal lowering,
and lowering cannot reach the highest weight line in $V_{\mathfrak g}(\nu)$.
In particular the multiplicity is at most one if $\nu\ne\xi$, since nonzero root spaces are one-dimensional.

Let $v=v_{r,a}$ and write $f_\alpha$ for a negative root vector
of weight $-\alpha$. For every $j>0$ the projection of
$(f_{\lambda_0-\theta}\otimes u^j)v$ to any adjoint summand is zero.
In $G_2$ the root $\lambda_0-\theta$ is $\alpha_1$, so this
follows from the defining relations by commuting with Cartan modes.
In $F_4$ it is $\alpha_2+2\alpha_3+\alpha_4$. Write the root
vector as a bracket of $f_4$ and $f_{\alpha_2+2\alpha_3}$.
The former kills $v$, and the latter in mode $j$ sends $v$
to weight $\theta+\alpha_4$, absent from the adjoint module.

Thus degree one consists of at most one copy of
$V_{\mathfrak g}(\eta)$. Its occurrence follows from the quotient
constructed in the proof of \cite[Corollary~6.3]{KR}.
Its highest line is spanned by $v'=(f_{\lambda_0-\eta}\otimes u)v$.
For $\nu\in\{\theta,\eta\}$, a summand of highest weight $\nu$ in degree two would require
a nonzero projection of $(\mathfrak g_{\nu-\eta}\otimes u)v'$ onto its highest line.
Here $(\mathfrak g_{\nu-\eta}\otimes u)v=0$. For $\nu=\eta$ this is a
positive Cartan mode, and for $\nu=\theta$ the root $\theta-\eta$ is positive.
Commuting past $f_{\lambda_0-\eta}\otimes u$ thus gives a multiple of
$(f_{\lambda_0-\nu}\otimes u^2)v$. For $\nu=\theta$ the projection vanishes
as above. For $\nu=\eta$, the simple root coordinates of $\lambda_0-\eta$ are
$(1,2,3,1)$ in $F_4$ and $(2,1)$ in $G_2$. In either case the root is
nonsimple, so it is a sum of two positive roots. Both corresponding negative root
vectors in mode one kill $v$, since their images would have weights strictly above
$\eta$ in degree one. Their bracket therefore kills $v$ as well. This excludes
every summand in degree two and finishes the verification.

\begin{proposition}\label{prop:pure-strings}
Fix $r$ and $a$. Each entry $(\lambda,h)$ with $h\le L$ in the corresponding
line of the table gives one vertex of $\mathcal A_s$ of finite weight $\lambda$
and one reference of finite weight $-\lambda$. These are all the possibilities.
Each vertex first occurs at width $ch-a$. Multiplication by $z$ gives its
successive occurrences at widths $ch-a+c,ch-a+2c,\ldots$.
\end{proposition}

\begin{proof}
At the finite lowest vertex of the summand $V_{\mathfrak g}(\lambda)$ in Cartan degree $a$,
the weight is $-\lambda$ since $w_0=-1$. The weight
$-\lambda-\theta$ does not occur in $(R_r)_a$. Indeed the maximum
absolute value on $h_\theta$ in each line is the largest $h$ in
that line, by dominance and Weyl symmetry, whereas $h+2$ exceeds
this bound. Thus $\varepsilon_0=0$ and $\varphi=h\Lambda_0$.
Likewise at the finite highest vertex $\varepsilon=h\Lambda_0$.

Write the lowest vertex as $\chi^\star$. By
Lemma~\ref{lem:primitive-strings}, $\chi$ has finite weight
$\lambda$, raising lengths $\varepsilon(\chi)=h\Lambda_0$
and degree $ch-a$. Hence $z^{L-h}\chi\in\mathcal A_s$ if
$L\ge h$. Conversely, a vertex $b^{\mathbf q}\chi\in\mathcal A_s$
has $q_i=0$ for all finite $i$. The lemma gives
$\deg\chi^\star=c(L-q_0)-(s-cq_0)=a$, and $\chi^\star$ is
finite lowest. Interchanging highest and lowest proves the assertion
for references.
\end{proof}

\subsection{Comparison of the constants}

If $\mathcal A_s$ is a singleton, the reduction in Section~\ref{subsec:reduction}
already gives $D_{s,v}=D_s^*$. Otherwise the pair $(\mathfrak g,r)$ is
$(F_4,3)$ or $(G_2,1)$. Write $x_1,x_2$ for the elements of $\mathcal A_s$
in order of increasing $h$. Their images $dx_1,dx_2$ under opposition are the
two references by Lemma~\ref{lem:duality} and Proposition~\ref{prop:pure-strings}.

We compare energies in the perfect crystal $P=B_{cs}$ of level $s$.
Its \emph{ground vertex} $g=z^s$ satisfies $\varepsilon(g)=\varphi(g)=s\Lambda_0$, so
$dg=g$ by uniqueness.

For $p,q\in P$ consider the \emph{mixed difference} of local energies
\[ F(p,q)=H(dp\otimes q)-H(dp\otimes g)-H(g\otimes q)+H(g\otimes g). \]
Write $p_j=S_cx_j$. By Lemmas~\ref{lem:duality} and~\ref{lem:scaleH},
\[ F(p_j,S_cb)-F(p_j,S_cu_s)=c\bigl(D_{s,dx_j}(b)-D_s^*(b)\bigr). \]
Indeed, $d p_j=S_c(dx_j)$, and $g$ is the reference for $P$.
It therefore suffices to prove $F(p_j,p_1)=F(p_j,p_2)$ for both $j$.

We use two properties of $F$. First, it is symmetric.
Indeed the map $x\otimes y\mapsto dy\otimes dx$ interchanges
raising and lowering and reverses the side of an arrow. These two
changes preserve the increments of $H$, since the self-exchange
is the identity. The map fixes $g\otimes g$, so it preserves
$H$ by connectedness.

Second, certain raises preserve $F$. Identify $P$ with the Demazure crystal
$u_{s\Lambda_0}\otimes P$ of Theorem~\ref{thm:single}. Write
$R_i(x)=(\varepsilon_i(x)-s\delta_{i0})_+$ for the raising length there.
If $R_i(x)>R_i(q)$, then
\begin{equation}\label{eq:one-raise}
 F(\widetilde e_i x,q)=F(x,q).
\end{equation}
Indeed, $\varphi_i(dx)=\varepsilon_i(x)$ exceeds both $\varepsilon_i(q)$ and
$\varepsilon_i(g)$. Thus $\widetilde f_i$ acts on the left in both
$dx\otimes q$ and $dx\otimes g$. Since self-exchange is the identity, the two
changes in local energy cancel. By symmetry we may also use \eqref{eq:one-raise} in
the second argument.

\smallskip\noindent\emph{A finite Demazure comparison.}
Write $x^+$ for the highest vertex in the finite component of $x$, and
$B_v(x^+)=\mathcal F_v\{x^+\}$ for its finite Demazure crystal indexed by $v$.
Fix a finite highest vertex $Q$. For a finite Weyl group element $\rho$, let
$Q_\rho$ be the extremal vertex of weight $\rho\operatorname{wt}(Q)$ in its
component. We claim that
\begin{equation}\label{eq:finite-test}
 x\in B_{\rho w_0}(x^+)\quad\Longrightarrow\quad F(x,Q_\rho)=F(x^+,Q).
\end{equation}

Choose a reduced expression $\rho w_0=s_{i_1}\cdots s_{i_m}$. Then
$w_0=s_{i_m}\cdots s_{i_1}\rho$ with lengths adding. Starting with $Q_\rho$,
we can therefore apply $s_{i_1},\ldots,s_{i_m}$ in this order, each time
starting at the top of the corresponding string. At step $k$, raise the first entry maximally
in color $i_k$. This preserves $F$ by \eqref{eq:one-raise}, since the second
entry is $i_k$-highest. Now lower the second entry to the other end of its string.
Every reverse raise preserves $F$, since the first entry is now $i_k$-highest.
Demazure recursion brings the first entry to $x^+$. The second ends at $Q_{w_0}$,
from which we can raise it to $Q$ with $x^+$ fixed. This proves \eqref{eq:finite-test}.

Suppose $x,y$ lie on the same string of color zero in the Demazure crystal and satisfy
\[ x\in B_{\rho w_0}(x^+),\qquad y\in B_{\rho w_0}(y^+),\qquad R_0(Q_\rho)\leq\min\{R_0(x),R_0(y)\}. \]
Then $F(x^+,Q)=F(y^+,Q)$. Indeed, every raise from the lower vertex to the higher
starts with zeroth raising length strictly greater than $R_0(Q_\rho)$.
Thus \eqref{eq:one-raise} with $Q_\rho$ fixed gives $F(x,Q_\rho)=F(y,Q_\rho)$.
We apply \eqref{eq:finite-test} at both ends.

\begin{lemma}\label{lem:comparison}
At the first width $s=s_*=c+1$ with two references, we have
$F(p_1,p_j)=F(p_2,p_j)$ for $j=1,2$.
\end{lemma}

\begin{proof}
Here $L=2$. Both $p_j=S_cx_j$ are finite highest, and
$R_0(p_j)=c\varepsilon_0(x_j)-s_*=2c-s_*=c-1$. Write $a=c-1$.
We define a projection $\pi$ onto the finite highest vertices with $R_0\leq a$. For $x\in P$, start at $b=x^+$ and repeat
\begin{equation}\label{eq:pi}
 b\longmapsto v=\widetilde e_0^{\,R_0(b)-a}b\longmapsto v^+
 \qquad\text{while }R_0(b)>a .
\end{equation}
Each iteration increases the $\delta$-degree in $u_{s\Lambda_0}\otimes P$.
Since this set is finite, the process stops. Denote its final vertex by $\pi(x)$. By the tensor rule
this is the last entry of the highest vertex reached from
$u_{a\Lambda_0}\otimes u_{s\Lambda_0}\otimes x$.
If $p=p^+$ and $R_0(p)\le a$, every raise in the projection preserves
$F(p,\cdot)$ by \eqref{eq:one-raise}. Thus $F(p,x)=F(p,\pi(x))$.

We will compare $p_1$ and $p_2$ with a common vertex $p_*$.
The projection identity allows us to replace $p_j$ in the second argument
by any $Q_j$ with $\pi(Q_j)=p_j$. We choose $Q_j$ finite highest so that
a suitable Weyl translate satisfies $R_0((Q_j)_\rho)=0$.

Appendix~\ref{app:energy} constructs $Q_j$ and two segments of strings of color zero
from $Y_i$ to $Z_i=\widetilde f_0^{\,a}Y_i$, with $R_0(Y_i)=0$.
It verifies the following facts in a single Demazure crystal.
\begin{enumerate}
\item For $i=1,2$ we have
$\pi(Y_i)=p_*$ and $\pi(Z_i)=\pi(Q_i)=p_i$.
\item There is a finite Weyl group element $\rho$ with $R_0((Q_j)_\rho)=0$
for both $j$. Each $Y_i,Z_i$ belongs to the finite Demazure crystal
$B_{\rho w_0}$ of its own component.
\item A finite Weyl group element $\sigma$ satisfies $R_0((Q_j)_\sigma)\le a$ for both $j$.
For every intermediate $v$ in \eqref{eq:pi} for $Y_i,Z_i$, we have
$v\in B_{\sigma w_0}(v^+)$.
\end{enumerate}

Fix $j$. Applying the comparison to $Y_i,Z_i$ with $\rho$ gives
$F(Y_i^+,Q_j)=F(Z_i^+,Q_j)$. During the projections we can use $\sigma$
instead, since each step starts at $b=b^+$ and stops at $R_0(v)=a$
before we raise in the finite colors. Thus $F(b,Q_j)=F(v^+,Q_j)$ at every
step. Hence $F(p_*,Q_j)=F(p_i,Q_j)$ for $i=1,2$.
Now all three first arguments are finite highest with $R_0\le a$, so we may
project the second argument to $\pi(Q_j)=p_j$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:scaleD}]
By Lemma~\ref{lem:comparison} and symmetry, $F(S_cx_j,S_cx_k)$ is independent
of $k$ for each $j$ at width $s_*$. We extend this equality to every
width $s=s_*+ct$, $t\ge0$.
Indeed, multiplication by $z^{ct}$ on the perfect crystals preserves all existing
arrows \cite[(4.8)]{KR}. It adds $ct$ to both the zeroth raising length and the
level, preserving each $R_i$. It preserves finite lowering lengths as well and thus
identifies whole finite components. Consequently every comparison in the proof of
Lemma~\ref{lem:comparison} remains valid on multiplying the vertices by $z^{ct}$.
The vertices $S_cx_j$ at the new width are exactly these translates by
Proposition~\ref{prop:pure-strings} and $S_c(z^t x)=z^{ct}S_c x$.

Thus the mixed difference identity gives constancy of $D_{s,v}-D_s^*$
on $\mathcal A_s$ for either reference. By the reduction in
Section~\ref{subsec:reduction}, we have $D_s=D_s^*$ at every width.
Since $S_cS_m=S_mS_c$ and $cs$ is perfect, the perfect case of the theorem
gives, for any $m\ge1$,
\[ D_{ms}(S_m b)=c^{-1}D_{cms}(S_m S_c b) =mc^{-1}D_{cs}(S_c b)=mD_s(b). \]
Each interaction term in the tensor energy scales by $m$ by
Lemma~\ref{lem:scaleH}. The same is now true of the intrinsic terms,
since similarity commutes with each exchange.
\end{proof}

\subsection{A common auxiliary crystal}

The inhomogeneous sum in \cite[Conjecture~3.2]{HKOTY} uses a
single auxiliary crystal in place of separate references for the
factors. We construct the required element, as suggested in
\cite[\S2.5, paragraph preceding (2.14)]{OSSv} with the reverse tensor convention.

\begin{corollary}\label{cor:common-reference}
Let $C_1,\ldots,C_t$ be the distinct KR factors occurring in an
untwisted exceptional tensor and $B_0=C_1\otimes\cdots\otimes C_t$.
There exists $v\in B_0$ with
$\varphi(v)=\ell(B_0)\Lambda_0$ such that for every
factor $C=C_j$,
\[ H_{B_0,C}(v\otimes b)-H_{B_0,C}(v\otimes u_C)=D_C(b) \qquad (b\in C). \]
Consequently the two sums agree after normalization at the finite top.
\end{corollary}

\begin{proof}
Order the auxiliary factors by weakly decreasing level
$L_1\ge\cdots\ge L_t$ and write $p_L=L\Lambda_0$.
In types $F_4,G_2$ let $r_0$ denote the node whose fundamental weight is the
highest short root and set $q_L=(L-1)\Lambda_0+\Lambda_{r_0}$.
These two weights suffice at level $L$. A perfect
factor in either type has vertices with
$\varepsilon=\varphi=p_L$ and with $\varepsilon=\varphi=q_L$,
since the associated permutation is trivial. In a nonperfect factor
the entry $h=1$ in Proposition~\ref{prop:pure-strings} gives the
two pairs
\[ (\varepsilon,\varphi)=(p_L,q_L),\ (q_L,p_L). \]

In $C_t$ take the unique reference if the factor is perfect and
the reference with $h=1$ otherwise. Given a suffix $y$ starting at
$C_{j+1}$ with $\varphi(y)=p_{L_{j+1}}$, choose $x\in C_j$
such that
\[ \varphi(x)=\varepsilon(y)+(L_j-L_{j+1})\Lambda_0 . \]
The tensor rule gives $\varepsilon(x\otimes y)=\varepsilon(x)$
and $\varphi(x\otimes y)=p_{L_j}$. In types $F_4,G_2$ the
required weight at each step is $p_{L_j}$ or $q_{L_j}$ by
induction. In type $E$ every factor is perfect, so every dominant
weight of the prescribed level is available. This constructs $v$,
and $L_1$ is the minimum level since the raising lengths of a
tensor dominate those of its first factor.

In the suffix beginning at $C_j$, move $C_j$ to the last position by successive
combinatorial $R$-matrices. The lowering string weight of the whole suffix remains
$p_{L_j}=L_j\Lambda_0$. By the tensor rule it dominates that of the last entry.
The level bound forces this entry to be a reference $v_j$ of
$C_j$. The braid relations and involutivity give the same last
entry if we first place the auxiliary factors in any prescribed order,
transporting $v$ by the exchanges.

By Section~\ref{sec:energies}, $H_{B_0,C}$ is the sum of the local
energies as $C$ crosses the auxiliary factors. A permutation of
these factors intertwines the exchanges with $C$ by the braid
relation. Hence it preserves this normalized local energy.

With $C_j$ last, the first crossing with the incoming $C$ is the
self-exchange on $v_j\otimes b$. It leaves the ordered pair unchanged.
Thus the vertex crossing the remaining factors is $v_j$, and
their contribution is independent of $b$. The assertion follows from Theorem~\ref{thm:scaleD}.
Applying it to each factor after its preceding exchanges gives
the equality of the normalized sums.
\end{proof}

\section{Passage to arbitrary widths}\label{sec:widths}

It remains to consider $F_4^{(1)}$ and $G_2^{(1)}$. In both cases $w_0=-1$
and all length-zero permutations are trivial. Order the factors by weakly decreasing
$s_j/c_{r_j}$ and choose a positive integer $m$ so that the levels
$L_j=ms_j/c_{r_j}$ are integral. For each node choose the word of
\cite[\S2.1]{KR} beginning with that node. We concatenate these words as in
Section~\ref{sec:fusion} at widths $m\mathbf s$.

The level $L_1$ of the highest weight factor on the left need not be divisible
by $m$. To apply Lemma~\ref{lem:one-congruence} we recover the parameters of
the first KR factor by reading the first word backwards.

\subsection{Divisibility of the string parameters}

\begin{proposition}\label{prop:congruence}
For every $\beta\in B_{m\mathbf s}$ one has
\[ P_{m\mathbf s}(\beta)\in m\mathbb Z^N \quad\Longleftrightarrow\quad \beta\in S_m(B_{\mathbf s}), \]
where $N$ is the total word length.
\end{proposition}

\begin{proof}
During the first word write the tensor as $x\otimes y$ as in the proof of
Lemma~\ref{lem:prefix-extraction}. Thus $x$ includes the highest weight factor on the left
and $y$ consists of the remaining KR factors. In a step of color $i$ write
\[ P=\varphi_i(x),\qquad Q=\varepsilon_i(y),\qquad R=\varphi_i(y),\qquad Z=\varphi_i(x\otimes y). \]
Let $y'$ denote the right entry after the maximal raise in color $i$. The tensor rule gives
\[ Z=R+(P-Q)_+,\qquad E=\varepsilon_i(y')=\min(P,Q),\qquad F=\varphi_i(y')=R+(Q-P)_+ . \]
Since $Z-F=P-Q$, we can reverse the step by
\[ P=E+(Z-F)_+,\qquad y=\widetilde f_i^{(F-Z)_+}y' . \]

We argue by induction on the number of factors, starting with
Lemma~\ref{lem:one-congruence}. Suppose that every recorded parameter $Z$ is
divisible by $m$. After the first word, \eqref{eq:prefix-extraction} gives
the parameters of the remaining tensor, since $\tau_1=1$. By induction
this tensor lies in the similarity image. Now read the first word
backwards. At each step $y'$ lies in that image, so $E$ and $F$ are
divisible by $m$. The two formulas then give divisibility of $P$ and
of the number of lowerings that recover $y$. Each group of $m$ lowerings
corresponds to one lowering before similarity, so $y$ stays in the image.
Since $x$ undergoes its own maximal raises throughout, the successive
values of $P$ are the parameters of the first factor. We conclude by
Lemma~\ref{lem:one-congruence}.

Conversely, start with a tensor in the similarity image. The same lemma gives divisibility of
all the separate parameters $P$ of the first factor. At each forward step $Q,R$ are
divisible by $m$, whence so are $Z$ and the number $(Q-P)_+$ of raises applied to $y$.
This preserves similarity on the remaining factors. Induction completes the proof.
\end{proof}

\subsection{Powers of matrix coefficients}

We compare the polynomials obtained from $Q(z)$ at widths $\mathbf s$
and $m\mathbf s$. We use the same support points for both fusion
products and write $v_{\mathbf s}^-=\dot w_0v_{\mathbf s}$.

\begin{lemma}\label{lem:power}
There is a graded homomorphism of current modules
\[ \Delta_m\colon V_{m\mathbf s}\longrightarrow V_{\mathbf s}^{\otimes m}, \qquad v_{m\mathbf s}^-\longmapsto (v_{\mathbf s}^-)^{\otimes m}. \]
For every $0\ne f\in V_{\mathbf s}^*$, the functional $f^{[m]}=f^{\otimes m}\circ\Delta_m$ is nonzero.
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:prefix-map}, split each width $ms_j$ into $m$ copies of $s_j$
before translation. Regrouping by copies gives a filtered homomorphism
$T_{m\mathbf s}\to T_{\mathbf s}^{\otimes m}$ for the cyclic filtration on the source and
the total tensor filtration on the target. The associated graded map
sends the highest generator to the tensor of highest generators.
Applying $\dot w_0$ gives the assertion about $v_{m\mathbf s}^-$.

The vector $v_{\mathbf s}^-$ is cyclic, since its finite submodule
contains $v_{\mathbf s}$. By the Poincar\'e--Birkhoff--Witt theorem and
polarization, powers of elements of $\mathfrak c$ span $U(\mathfrak c)$.
Choose $X\in\mathfrak c$ with $f(X^h v_{\mathbf s}^-)\ne0$ for some
$h\ge0$, and take the least such $h$ for this $X$. In the coproduct of
$X^{mh}$ every term with an exponent below $h$ contributes zero. Hence
\[ f^{[m]}(X^{mh}v_{m\mathbf s}^-)=\frac{(mh)!}{(h!)^m}\,f(X^h v_{\mathbf s}^-)^m\ne0 . \]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} in exceptional types]
Theorem~\ref{thm:fusion} treats the perfect widths. In the remaining
cases each root subgroup in $Q(z)$ acts diagonally on tensor products,
so Lemma~\ref{lem:power} gives
\[ \mathcal E_{m\mathbf s}(f^{[m]})=\mathcal E_{\mathbf s}(f)^m. \]
For $f\ne0$ the left side is nonzero by the lemma and Theorem~\ref{thm:fusion}. Thus
$\mathcal E_{\mathbf s}$ is injective. Write $\mathbf p(f)$ for the leading exponent
of $\mathcal E_{\mathbf s}(f)$. Expand $f^{[m]}$ in the basis of
Theorem~\ref{thm:fusion}. Among the terms with nonzero coefficient the largest
leading monomial cannot cancel, since the leading exponents are distinct.
Thus $m\mathbf p(f)=P_{m\mathbf s}(\beta)$ for some $\beta\in B_{m\mathbf s}$.
Proposition~\ref{prop:congruence} places $\beta$ in the similarity image.

Row reduction on the monomials occurring in a polynomial basis shows
that the number of distinct leading exponents equals the dimension of
the polynomial space. Thus the inclusion just proved is an equality,
by \eqref{eq:dimension} and injectivity of $P_{m\mathbf s}$,
\[ \{m\mathbf p(f)\mid 0\ne f\in V_{\mathbf s}^*\} = \{P_{m\mathbf s}(S_m b)\mid b\in B_{\mathbf s}\}. \]
It remains to recover both gradings from these sets. Write $\beta_a=\bar\beta_a+n_a\delta$
for the roots of Section~\ref{sec:fusion}, and $\Lambda_{\mathbf s}=\sum_j s_j\omega_{r_j}$.
For $\mathbf p=(p_1,\ldots,p_N)$, the coefficient of $z^{\mathbf p}$ in
$Q(z)v_{\mathbf s}^-$, if nonzero, has finite weight and current degree
\[ \left(w_0\Lambda_{\mathbf s}+\sum_a p_a\bar\beta_a,\ \sum_a p_a n_a\right). \]
Thus functionals supported on different pairs of weight and degree have disjoint monomial
supports. We may therefore perform elimination separately for each pair.
Replacing $(\mathbf s,\mathbf p)$ by $(m\mathbf s,m\mathbf p)$ multiplies both
entries by $m$. At the perfect widths the pair
belonging to $P_{m\mathbf s}(S_m b)$ is
$(\operatorname{wt}(S_m b),-D_{B_{m\mathbf s}}(S_m b))$ by Theorem~\ref{thm:fusion}. This is
$m(\operatorname{wt}(b),-D_{B_{\mathbf s}}(b))$ by similarity and Theorem~\ref{thm:scaleD}.
The desired identity follows. Permuting the factors preserves the fusion filtration and the
normalized energy, so the order of the factors is immaterial.
\end{proof}

\section{The fermionic formula and the general case}\label{sec:fermionic}

We realize twisted fusion products in tensor products of level-one
Demazure modules. This gives the remaining twisted cases of
Theorem~\ref{thm:main} and allows us to fuse in groups. We then use
the fermionic formula to complete the proof in untwisted type and
deduce Corollary~\ref{cor:main}.

\subsection{Columns of fundamental modules}
Write $\nu=\sum_k s_k\omega_{r_k}$ for the highest finite weight of
the tensor product. Draw an array with row lengths $s_k$ and fill each
box of row $k$ with $r_k$. For $1\le j\le\max_k s_k$ the
weight of column $j$ is $\nu_j=\sum_{k:s_k\ge j}\omega_{r_k}$.
A map is \emph{pointed} if it preserves the specified cyclic generators.

We will also allow \emph{fusion in groups}. Partition the positions
into groups $J$ and take the ordinary fusion product within each
group at distinct auxiliary points. In twisted type we do this on
the simply laced cover with the lifts of Section~\ref{subsec:current}.
Translate the resulting modules to points $c_J$ with pairwise
distinct $e$-th powers. In twisted type take $c_J\ne0$ and restrict
to $\mathfrak c$ after translation. In the hyperspecial realization,
negative powers act by their Taylor expansions truncated at the
relevant jet order. We call the fusion of these translated modules
the \emph{outer fusion product}. Singletons give the original construction,
since the fusion of one graded factor recovers that factor.

In twisted type $w_0=-1$ and $c_r=1$ for every finite node.
For a dominant finite weight $\gamma$ write
$t_{-\gamma}=x\Gamma$, with $x$ in the affine Weyl group and
$\Gamma$ of length zero. Denote by $D(1,\gamma)$ the level-one
Demazure module $D_x(\Lambda_{\Gamma(0)})$, with its finite highest
vector of weight $\gamma$ in degree zero.

\begin{proposition}\label{prop:extra-twisted}
In every twisted type the fusion product $V_{\mathbf s}$ is isomorphic
as a pointed graded current module to the submodule of
$\bigotimes_j D(1,\nu_j)$ generated by the tensor of the finite highest
vectors. In particular its pointed graded isomorphism class is independent
of the allowed support points. Its character is
\[ \operatorname{ch}_t V_{\mathbf s}=\sum_{b\in B}t^{-D_B(b)}e^{\operatorname{wt}(b)}. \]
\end{proposition}

\begin{proof}
Consider the width-one modules in column $j$. For use in
Proposition~\ref{prop:groups} we allow arbitrary groups in the column.
The outer tensor is cyclic by interpolation as in
Section~\ref{subsec:current}. In the hyperspecial case
\cite[Lemma~6.2]{KV} gives simultaneous surjectivity for all finite jet orders.

On the cover, currents of positive root weight annihilate the
generator of each inner fusion product. The Cartan currents act on
it by evaluation at zero, since their positive modes act by scalars
before passage to the associated graded. Translation moves the
evaluation to $c_J$. These assertions extend to Laurent modes by
Taylor expansion in the hyperspecial case. By \cite[\S1.8]{KV}
the currents of positive finite weight in this case, including
the half-root currents, are sums of positive root currents of
the cover. The zero-weight modes are Cartan currents and the
finite Cartan acts by constant modes. For the other twisted types
these properties follow from the orbit description.

The outer generator thus has finite weight $\nu_j$ and is killed by
all currents of positive finite weight. Zero-weight modes of positive
degree kill its class in the outer associated graded, and finite
integrability gives the relations $f_i^{1+\nu_j(h_i)}=0$ on this class.
These are the defining relations of the \emph{graded local Weyl module}
of weight $\nu_j$, which is $D(1,\nu_j)$ by \cite[Theorem~5.0.2]{FK}
for $a_0=1$ and \cite[Theorem~2]{CIK} for $a_0=2$.

Both fusions preserve dimension. By \eqref{eq:dimension} the column
therefore has dimension $\prod_{k:s_k\ge j}|B^{r_k,1}|$.
After adjoining $u_{\Lambda_0}$, the equal-level case of
Theorem~\ref{thm:mixed} or \cite[Proposition~5.16]{NaoiD}
identifies the column crystal with the Demazure crystal for
$t_{-\nu_j}$. All intermediate level differences vanish and the
translation lengths add. Thus the surjection from $D(1,\nu_j)$
onto the column fusion product is an isomorphism.

We now take singleton groups. Split each covering module of width
$s_k$ into $s_k$ factors of width one
by the homomorphism in the proof of Lemma~\ref{lem:prefix-map}. In the
hyperspecial case this is the Cartan inclusion at the common evaluation
point. Grouping by columns and passing to the associated graded gives a
pointed map $V_{\mathbf s}\to\bigotimes_j D(1,\nu_j)$.

Order the widths so that $s_1\ge\cdots\ge s_p$ and set $s_{p+1}=0$.
Permuting the classical factors preserves the cyclic filtration, and the
combinatorial $R$-matrix preserves normalized energy as in
Section~\ref{subsec:energy}. For a prefix of length $k$ write
\[ d_k=s_k-s_{k+1},\qquad \gamma_k=\sum_{l\le k}\omega_{r_l},\qquad t_{-\gamma_k}=x_k\Gamma_k . \]
For $s_{k+1}<j\le s_k$ we have $\nu_j=\gamma_k$.
Write $\Lambda^{(k)}=\Lambda_{\Gamma_k(0)}$.
For each $d_k>0$ the Cartan inclusion restricts to
\[ D_{x_k}(d_k\Lambda^{(k)})\hookrightarrow D(1,\gamma_k)^{\otimes d_k}. \]
Indeed, applying $x_k$ to the highest lines identifies the extremal
lines, and applying $w_0$ then identifies the finite highest lines.
We place the latter in degree zero. Each image is a current submodule
containing the tensor of the finite highest vectors. By cyclicity our map
therefore factors, after permuting columns, as
\[ V_{\mathbf s}\longrightarrow\bigotimes_{k:d_k>0}D_{x_k}(d_k\Lambda^{(k)})\hookrightarrow\bigotimes_j D(1,\nu_j). \]
Here $x_k$ is the product of the reflections in the first $k$ words
of Section~\ref{sec:fusion}. In the exceptional cases the first arrow
agrees with the map of Lemma~\ref{lem:prefix-map} on the cyclic vector,
so Theorem~\ref{thm:fusion} proves both assertions.

For the remaining twisted types each $B^{r,s}$ is perfect of level
$s$ by \cite[Theorem~5.12]{NaoiD}. The construction in the proof of
\cite[Proposition~5.16]{NaoiD} extends the isomorphism of full subgraphs
to a strict embedding of crystals with weights modulo $\delta$,
\[ \Psi\colon B(s_1\Lambda_0)\otimes B\longrightarrow\bigotimes_{k=1}^p B(d_k\Lambda^{(k)}). \]
As in the proof of Theorem~\ref{thm:mixed}, we apply the perfect crystal
isomorphism to the entire first pair. If $p>1$, we relabel all colors
by $\Gamma_1^{-1}$ \cite[Proposition~5.5]{NaoiD} and embed $B(s_1\Lambda_0)$
as the highest component of $B(d_1\Lambda_0)\otimes B(s_2\Lambda_0)$.
We then apply the construction recursively to the second factor and the
remaining KR crystals and restore the colors by $\Gamma_1$.
Thus maximal raises commute with $\Psi$. At each step
\cite[Theorem~5.13]{NaoiD} identifies the subset
$u_{s_k\Lambda_0}\otimes B^{r_k,s_k}$ with a Demazure crystal
before relabeling. Maximal raises along its word leave the highest
vertex. Lemma~\ref{lem:prefix-extraction} now gives
distinct exponent vectors $P_{\mathbf s}(b)$.
All the positive real root vectors in \eqref{eq:prefix-polynomial} belong
to $\mathfrak c$. The global basis argument of Theorem~\ref{thm:fusion}
therefore gives $|B|$ independent functionals on the image. This
proves injectivity by \eqref{eq:dimension}.

The functional for $b$ is supported on finite weight $\operatorname{wt}(b)$
in degree
\[ \bigl(\operatorname{wt}(\Psi(u_{s_1\Lambda_0}\otimes b)) -\operatorname{wt}(v^-)\bigr)(\partial) =\sum_a P_a\beta_a(\partial). \]
For $u_B$ this degree is zero by uniqueness of the line of weight $\nu$.
Subtracting the value at $u_B$ in \cite[Theorem~7.1, (7.1)]{NaoiD}
gives $-D_B(b)$ for the degree at $b$. The pairing with $\partial$
counts the coefficient of $\alpha_0$ even when $\delta(\partial)=2$.
\end{proof}

\subsection{Fusion in groups}
For a partition into groups $J$ as above, let $T$ be the tensor
of the translated group modules and $v$ the tensor of their
generators. Filter $T$ by $F_dT=U(\mathfrak c)_{\le d}v$.

\begin{proposition}\label{prop:groups}
There is a unique graded $\mathfrak c$-isomorphism
$\operatorname{gr}_F T\simeq V_{\mathbf s}$ sending the class of $v$
to $v_{\mathbf s}$.
\end{proposition}
\begin{proof}
Interpolation gives cyclicity, as in Section~\ref{subsec:current}
and the column calculation above. Hence
$\dim\operatorname{gr}_F T=\dim V_{\mathbf s}$.

In untwisted type fix a finite node $i$ and an integer $r\ge1$. Write
\[ f_i(z)=\sum_{j\ge0}(f_i\otimes u^j)z^{-j-1},\qquad m_J(r)=\sum_{k\in J:\,r_k=i}\min(r,s_k). \]
On the group at $c_J$ the series is the expansion at infinity of
$\sum_{j\ge0}(f_i\otimes(u-c_J)^j)(z-c_J)^{-j-1}$, a finite sum.
By \cite[Theorem~3.3]{NaoiT} its $r$th power on the group generator
has pole order at most $m_J(r)$. A term in the multinomial expansion
uses a power $r_J\le r$ on group $J$, and $m_J(r_J)\le m_J(r)$.
Thus $Q(z)f_i(z)^r v$ is polynomial, where
\[ Q(z)=\prod_J(z-c_J)^{m_J(r)}=\sum_{s=0}^m q_s z^{m-s},\qquad m=\sum_J m_J(r),\quad q_0=1. \]
Write $R_j=[z^{-r-j}]f_i(z)^r$ for $j\ge0$. If $r+j>m$, the coefficient
of $z^{m-r-j}$ gives
\[ R_jv=-\sum_{s=1}^{\min(m,j)}q_s R_{j-s}v\in F_{j-1}T. \]
Here $F_{-1}T=0$. These are precisely Naoi's relations on the graded
generator. Currents of positive root weight annihilate $v$ and Cartan currents act
on it by scalars, giving the highest weight relations. We obtain a
surjection $V_{\mathbf s}\to\operatorname{gr}_F T$ preserving generators,
hence an isomorphism by dimension.

In twisted type apply the row maps of
Proposition~\ref{prop:extra-twisted} within each group on the cover.
Use the same auxiliary point for a row and for its entry in every
column. The coproduct preserves total current degree on the cover.
Passing to the associated graded therefore gives a pointed map from
each group fusion to the tensor of its column fusions. Translate
these maps to $c_J$, restrict to $\mathfrak c$ and regroup by columns.
The coproduct now preserves total degree for $\partial$, so the
resulting map respects the outer filtrations.

The column calculation in Proposition~\ref{prop:extra-twisted}
identifies the outer fusion product of column $j$ with $D(1,\nu_j)$.
Thus the associated graded map sends the class of $v$ to the tensor
of the finite highest vectors in $\bigotimes_jD(1,\nu_j)$. Its image
is the cyclic submodule identified there with $V_{\mathbf s}$.
Equality of dimensions proves the claim.
\end{proof}

\subsection{The fermionic formula}
Let $n_{a,j}$ be the number of factors $B^{a,j}$, so that
$\nu=\sum_{a,j}j n_{a,j}\omega_a$. For $i\in I_0$ set
$\eta_i=\max\{k_i/a_i,a_0\}$. In the notation of \cite[(2.1)]{HKOTT}
our $c_i,\eta_i$ are $t_i,t_i^\vee$, respectively. Thus $\eta_i=1$
in untwisted type. In the two exceptional twisted types $\eta_i$
is the multiplier of Section~\ref{sec:twisted}.

We use the auxiliary root system and weight map $\iota$ of
\cite[(4.1)--(4.3)]{HKOTT}. Except in $A_{2n}^{(2)}$ we take
$\widetilde\alpha_a=\alpha_a$ and $\iota$ to be the identity.
In $A_{2n}^{(2)}$ take the simple roots $\widetilde\alpha_a$
and fundamental weights $\widetilde\omega_a$ of $B_n$, with long
roots of squared length four and short roots of squared length two.
For $n=1$ the unique simple root of $B_1$ is short. The map from
the $C_n$ weight lattice to the $B_n$ weight lattice is given by
\[ \iota(\omega_a)=\widetilde\omega_a\quad(a<n),\qquad \iota(\omega_n)=2\widetilde\omega_n . \]
In this type $c_a=1$ and $\eta_a=2$ for every finite node.

For $a,b\in I_0$ and $i,j\ge1$, define the symmetric matrix
\[ K_{ai,bj}=(\widetilde\alpha_a,\widetilde\alpha_b)\min(c_b i,c_a j). \]
For a dominant finite weight $\lambda$, a finitely supported array of
nonnegative integers $m=(m_{a,i})$ is \emph{admissible} if
\[ \sum_{a,i} i m_{a,i}\widetilde\alpha_a=\iota(\nu-\lambda) \]
and all its \emph{vacancy numbers} are nonnegative, where
\[ p_{a,i}=\sum_j\min(i,j)n_{a,j}-\eta_a^{-1}\sum_{b,j}K_{ai,bj}m_{b,j}. \]
For integers $P,h\geq0$, write
\[ \begin{bmatrix}P+h\\h\end{bmatrix}_z=\prod_{k=1}^h\frac{1-z^{P+k}}{1-z^k} \]
for the \emph{Gaussian binomial coefficient}. Define
\[ c(m)=\tfrac12m^{\mathsf T}K m,\qquad L(m)=\sum_{a,i,j}\eta_a m_{a,i}\min(i,j)n_{a,j}. \]
In these terms \cite[(4.5)--(4.10)]{HKOTT} gives
\[
 M_\infty(W,\lambda,q)=
 \sum_{m\ \mathrm{admissible}}q^{c(m)-L(m)}
 \prod_{a,i}\begin{bmatrix}p_{a,i}+m_{a,i}\\m_{a,i}\end{bmatrix}_{q^{\eta_a}}.
\]

For comparison with the fusion grading we use the variable $t=q^{-1}$.
Multiplying the vacancy numbers by $\eta_a m_{a,i}$ and summing gives
$\sum_{a,i}\eta_a m_{a,i}p_{a,i}=L(m)-2c(m)$.
The identity
$\left[\begin{smallmatrix}P+h\\h\end{smallmatrix}\right]_{z^{-1}}
=z^{-Ph}\left[\begin{smallmatrix}P+h\\h\end{smallmatrix}\right]_z$
therefore changes the exponent of $t$ at $q=t^{-1}$ to
$L(m)-c(m)-(L(m)-2c(m))=c(m)$. Thus
\[
 M_\infty(W,\lambda,t^{-1})=
 \sum_{m\ \mathrm{admissible}}t^{c(m)}
 \prod_{a,i}\begin{bmatrix}p_{a,i}+m_{a,i}\\m_{a,i}\end{bmatrix}_{t^{\eta_a}}.
\]
This is the cocharge form of the fermionic formula
\cite[(4.1)--(4.5)]{OSSv}. For each $(a,i)$ the Gaussian factor
sums over partitions in an $m_{a,i}$ by $p_{a,i}$ rectangle, with
each box contributing $\eta_a$ to the exponent of $t$.

\subsection{Comparison of multiplicities}
Let $F_\lambda(t)$ denote the graded multiplicity of the simple
$\mathfrak g$-module of highest weight $\lambda$ in $V_{\mathbf s}$.
Write $X_\lambda(t)$ for the sum of $t^{-D_B(b)}$ over finite
highest elements of weight $\lambda$. Energy is constant on each
finite component by Lemma~\ref{lem:increment} in exceptional types
and \cite[\S6]{NaoiD} otherwise. Since each component has a unique
finite highest element, Theorem~\ref{thm:main} is equivalent to
$F_\lambda(t)=X_\lambda(t)$ for every $\lambda$.
Corollary~\ref{cor:main} asserts $X_\lambda(t)=M_\infty(W,\lambda,t^{-1})$.

\begin{proof}[Completion of the proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:main}]
In every untwisted type we have
$F_\lambda(t)=M_\infty(W,\lambda,t^{-1})$ by the multiplicity
formula of Ardonne--Kedem and Di Francesco--Kedem \cite{AK,DFK}
in the form of \cite[Theorem~7.1 and Remark~7.2]{NaoiF}.
In the exceptional twisted types we apply
\cite[(1.2)--(1.3), Definition~2.4 and Theorem~1.2]{Lin} to the translated
modules on the cover. Here $c_a=1$ and
$(\alpha_a,\alpha_b)=\eta_a a_{ab}$, so
$K_{ai,bj}=\eta_a a_{ab}\min(i,j)$. Thus Lin's quadratic exponent is
$c(m)-L(m)$, and inversion gives the Gaussian bases $t^{\eta_a}$.

For the seven exceptional types Section~\ref{sec:widths} gives
$F_\lambda(t)=X_\lambda(t)$. The preceding multiplicity formulas
therefore prove Corollary~\ref{cor:main} in these types.
For the inhomogeneous formula of \cite[Conjecture~3.2]{HKOTY} in
untwisted exceptional types, Corollary~\ref{cor:common-reference}
shows that a common auxiliary crystal gives the same energy differences.

In nonexceptional types we use the bijection and virtualization of
\cite[Theorems~3.10 and~4.7]{OSSc}, with cocharge as in
\cite[(4.4)--(4.6)]{OSSv}. We first match the signs. After reversing
the written order of the tensor, a raise of color zero increases
the local contribution to $-D_B$ by one if it acts on the left
both before and after exchange. It decreases that contribution by
one if it acts on the right both times. This is the sign in
\cite[(6.2)--(6.3)]{OSSS}, opposite to the one in
\cite[(4.3), arXiv version]{OSSc}.

In types $A$ and $D$ the statistic with this sign equals cocharge
under the bijection with complemented riggings, by
\cite[Proposition~4.9 and Theorem~5.3]{OSSF} and
\cite[Theorem~6.6]{OSSS}, respectively. For a single factor one can
also check the intrinsic normalization from \cite{NaoiF}. Each finite
highest weight occurs at most once in these types, so equality of the
one-dimensional sums determines the statistic on every finite component.

We check this convention in the virtualization argument of
\cite[Theorem~4.7]{OSSc}. Write $b\mapsto\widehat b$ for the embedding
into a tensor product of type $A$ or $D$, and $\gamma_0$ for the
number of ambient raises of color zero representing one such raise. In
$A_{2n}^{(2)}$ we use the convention without a dagger, with
$\gamma_0=1$ and $\gamma_n=2$ \cite[\S2.4]{OSSc}.
For $C=B^{r,s}$ of minimum level $L$, each factor of $\widehat C$
has level $\gamma_0s/c_r\le\gamma_0 L$ by \cite[(2.4)--(2.5)]{OSSc}.
On $C$ allow all finite raises and those of color zero with
$\varepsilon_0>L$. The proof of Lemma~\ref{lem:increment} applies
with the reference of \cite[\S6]{NaoiD}. Thus $-D_C$ is unchanged by
finite raises and increases by one at each allowed raise of color zero.
Since $-D_C$ is bounded, only finitely many raises of color zero can
occur. Between them the finite weight strictly increases in a finite
set, so every sequence terminates. At a terminal vertex
$\varepsilon\le L\Lambda_0$, with equality by minimality. This vertex
is unique \cite[following Theorem~5.12]{NaoiD}.

Finite raises lift to finite raises. Since
$\varepsilon_0(\widehat b)=\gamma_0\varepsilon_0(b)$, each of the
$\gamma_0$ steps lifting an allowed raise of color zero starts with
raising length greater than $\gamma_0 L$. Thus
$D_{\widehat C}(\widehat b)-\gamma_0D_C(b)$ is constant along all
allowed raises and hence constant on $C$. It vanishes at the top.
For a pair $x\otimes y$, the difference
$\varphi_0(\widehat x)-\varepsilon_0(\widehat y)$ is a multiple of
$\gamma_0$. Each ambient raise of color zero increases it by one.
If the initial difference is negative, it stays negative until the
last raise has acted. If it is nonnegative, it stays nonnegative.
Thus all $\gamma_0$ raises act on the same side. The same reasoning
applies after exchange, which commutes with virtualization by the
left face of the diagram in \cite[(4.2), proof of Theorem~4.7]{OSSc}.
Summing \eqref{eq:local} over the $\gamma_0$ steps gives the factor
$\gamma_0$ for the local terms, with both energies normalized at the top.
The tensor recursion \eqref{eq:intrinsic} now gives
$D_{\widehat B}(\widehat b)=\gamma_0D_B(b)$.
The bijection commutes with virtualization, and cocharge scales by
$\gamma_0$ \cite[Theorem~3.10 and (4.4a)]{OSSc}. Dividing the ambient
identity by $\gamma_0$ proves the equality of statistics. Summing over
finite highest elements gives $X_\lambda(t)=M_\infty(W,\lambda,t^{-1})$.

This proves Corollary~\ref{cor:main}. Combining it with the untwisted
multiplicity formula gives Theorem~\ref{thm:main} in nonexceptional
untwisted type. Proposition~\ref{prop:extra-twisted} proves
Theorem~\ref{thm:main} in all remaining twisted types.
\end{proof}

\smallskip\noindent\emph{Example.}
In $A_2^{(2)}$ take two fundamental factors and $\lambda=\omega_1$.
Since $\iota(\nu-\lambda)=2\widetilde\omega_1=\widetilde\alpha_1$,
the only admissible array has $m_{1,1}=1$ and all other entries zero.
Here $p_{1,1}=1$, $c(m)=1$ and $L(m)=4$. Hence
\[ M_\infty(W,\omega_1,q)=q^{-3}(1+q^2),\qquad F_{\omega_1}(t)=t+t^3 . \]
The Gaussian base is $q^2$, while the affine raising operator has
degree one. For $\lambda=0$ the arrays $m_{1,2}=1$ and $m_{1,1}=2$,
with other entries zero, give $F_0(t)=t^2+t^4$. Together with
$F_{2\omega_1}(t)=1$ this gives graded dimension
$3+2t+t^2+2t^3+t^4$.

\smallskip\noindent\emph{Example.}
In type $G_2^{(1)}$ take $B=B^{1,4}\otimes B^{1,2}\otimes B^{1,1}$
and $\lambda=5\omega_1+\omega_2$. Since $7\omega_1-\lambda=\alpha_1$,
the only possible array has $m_{1,1}=1$ and all other entries zero.
Its vacancy numbers are $p_{1,i}=\min(i,4)+\min(i,2)-1$ and $p_{2,i}=1$.
In particular $p_{1,1}=1$, while $c(m)=1$ and $L(m)=3$. Hence
\[ q^{-D_{\rm ext}}X_\infty(B,\lambda,q)=q^{-2}(1+q). \]
The two finite highest elements of weight $\lambda$ have normalized energies
$-2$ and $-1$ for either reference in $B^{1,4}$. The corresponding
graded multiplicity in the fusion product is $t+t^2$.

\section{The filtration on a quantum affine tensor product}\label{sec:quantum}

To keep the full character at a singular parameter, we form the cyclic
module along a general line before taking its fiber. Comparing these
limits proves Theorem~\ref{thm:quantum} and gives the polynomial basis
in Theorem~\ref{thm:family}. We use the weights $\nu,\nu_j$ of
Section~\ref{sec:fermionic} and $\mathbb K,U'$ of Section~\ref{subsec:generic}.

\subsection{Generation by the quantum parabolic algebra}
Let $d_i$ be the relatively prime positive integral symmetrizers of
the affine Cartan matrix and set $v_i=v^{d_i}$. We work with
finite-dimensional integrable modules of type~1, so $K_i$ acts on
weight $\lambda$ by $v_i^{\langle h_i,\lambda\rangle}$.
We use the coproduct of Section~\ref{sec:fusion},
\[ \Delta(E_i)=E_i\otimes K_i^{-1}+1\otimes E_i,\qquad \Delta(F_i)=F_i\otimes 1+K_i\otimes F_i . \]
The coproduct restricts to $P_v$ and preserves total degree.
At level zero $K_0$ acts by a scalar on each finite weight space.
Including it in degree zero leaves the filtration unchanged, even when
$a_0=2$.

\begin{lemma}\label{lem:parabolic}
If a finite-dimensional integrable $U'$-module $W$ of type~1 and
level zero is generated by a weight vector $w$, then $P_vw=W$.
\end{lemma}
\begin{proof}
Write $S=P_vw$ and let $S_m$ be its subspace of $h_0$-weight $m$.
At level zero $s_0$ acts on finite weights by a finite Weyl reflection.
Since $S$ is a finite quantum group module, $\dim S_m=\dim S_{-m}$.
For $m\ge0$, $E_0^m$ is an isomorphism from weight $-m$ to weight
$m$ on the ambient module by the rank-one string decomposition. It is
therefore bijective from $S_{-m}$ to $S_m$.

For the largest $m$ in $S$, every vector in $S_m$ is killed by $E_0$.
By the rank-one string decomposition $S_{-m}=F_0^m S_m$.
Raising from $S_{-m}$ gives the full strings through $S_m$ inside $S$.
Quotient the ambient rank-one module and $S$ by the
sum of these strings. The image of $S$ still has symmetric weight
multiplicities and is stable under $E_0$. Induction on dimension gives
$F_0 S\subseteq S$, so cyclicity implies $S=W$.
\end{proof}

\smallskip\noindent\emph{Example.}
Cyclicity matters even for two fundamental modules in type $A_1^{(1)}$.
In each factor take weight vectors $x_\pm$ of weights $\pm1$ with
$F_1x_+=x_-$, and write $x_{\epsilon\eta}=x_\epsilon\otimes x_\eta$.
Take $E_0=aF_1$ on the first factor and $E_0=bF_1$ on the second. Then
\[ F_1x_{++}=x_{-+}+v x_{+-},\qquad E_0x_{++}=av x_{-+}+b x_{+-}. \]
For $b\ne av^2$ the finite summand of highest weight two occurs in degree
zero and the trivial summand in degree one. For $b=av^2$, the operator
$E_0$ preserves the first summand since it commutes with $F_1$.
The filtration then misses the trivial summand.

\subsection{The polynomial family and its limits}
Fix the KR factors and write $S=\mathbb K[z_1,\ldots,z_p]$. On factor $k$
replace $E_0$ by $z_kE_0$ and leave the other generators of $P_v$
unchanged. This gives an action of $P_v$ even at $z_k=0$, since its
relations are homogeneous. Write $\mathcal W$ for the tensor over $S$
and $w$ for the tensor of the top vectors. Define
\[ \mathcal N=S P_vw\subseteq\mathcal W,\qquad G_d\mathcal N=S(P_v)_{\le d}w . \]
In the polynomial grading each $z_k$ has degree one and constant tensors
have degree zero. A word of degree $d$ applied to $w$ is homogeneous of
degree $d$. In the filtration $G$ all scalars in $S$ have degree zero.

Over $S_{\rm tor}=S[(z_1\cdots z_p)^{-1}]$ the full loop action is
defined and $S_{\rm tor}\mathcal N=S_{\rm tor}U'w$. Indeed, the
right side is a finite module over the Noetherian ring $S_{\rm tor}$.
Each of its fibers is a cyclic integrable $U'$-module of type~1 and
level zero. The weight decomposition and the nilpotence bounds for
the Chevalley generators pass to the fiber from the ambient tensor.
Lemma~\ref{lem:parabolic} and Nakayama's lemma give the equality.

\smallskip\noindent\textbf{Limits along lines.}
Fix $\mathbf a\in\mathbb K^p$. We take a line
$\mathbf z=\mathbf a+\tau\mathbf b$ through $\mathbf a$ and write
$R=\mathbb K[\tau]_{(\tau)}$. Set
\[ N_R=R P_vw\subset R\otimes_S\mathcal W,\qquad W^{\rm lim}=N_R/\tau N_R . \]
Here $N_R$ is the \emph{image} of $R\otimes_S\mathcal N$. Injectivity
will follow from Theorem~\ref{thm:family}.

For fixed $\mathbf a$ we choose $\mathbf b$ in a nonempty Zariski
open set, which we shrink finitely many times. For any prescribed
nonempty open set $U$ the line meets $U$ generically as soon as
$\mathbf a+\mathbf b\in U$.
By Section~\ref{subsec:generic} and Lemma~\ref{lem:parabolic},
words on $w$ span the generic tensor. We first impose this open
condition on the line. Then $N_R$ is free of full rank over the
discrete valuation ring $R$ and splits into weight submodules.
Its reduction is cyclic over $P_v$ and has the finite character of the
tensor product. At a cyclic point of the torus it is the given
tensor by Lemma~\ref{lem:parabolic} and Nakayama's lemma.

For each $\mathbf a$ we prove the module assertions of
Theorem~\ref{thm:quantum} for $W=W^{\rm lim}$ along a general line.
The comparison maps are first defined over $\mathbb K(\tau)$.
A pointed intertwiner carries the $R$-span of words on the first
generator into the corresponding span on the second. We can therefore
reduce its restriction even if its matrix on the ambient tensors has poles.

\subsection{Specialization at \texorpdfstring{$v=1$}{v = 1}}
Write $H(W)=\operatorname{gr}_G W$ and denote its generator
by $\bar w$. In each comparison choose a common finite extension of
$\mathbb C(v)$ over which the modules, generators and maps are defined.
Let $A$ be a discrete valuation ring of this field at a place above
$v=1$, with maximal ideal $\mathfrak m$. Let $P_A$ be the
$A$-subalgebra generated by $K_i^{\pm1}$ for $i\in I$, the finite
Chevalley generators and $E_0$. For a finite-dimensional graded cyclic
$P_v$-module $H$ with homogeneous weight generator $x$, define
\[ L(H)=P_Ax,\qquad \operatorname{sp}H=L(H)/\mathfrak m L(H). \]
The words in the generators applied to $x$ are homogeneous in degree
and weight, so $L(H)$ splits accordingly. The grading bounds the number
of occurrences of $E_0$. Between successive occurrences we order the
finite generators by triangular decomposition.
Commuting $E_i$ past $F_i$ introduces only quantum integers on weight
vectors. The finite weight set bounds the lengths of the resulting raising
and lowering words. Thus $L(H)$ is finitely generated and torsion free,
hence free of full rank in each degree and weight. The generator survives
reduction, since otherwise $L(H)=\mathfrak m L(H)$.

On $\operatorname{sp}H$ the positive Chevalley generators and the finite
negative generators satisfy their respective Serre relations. The mixed
brackets specialize to the usual ones, with the coroots acting by the
weights. These are the relations of the standard parabolic with finite
Levi factor after imposing level zero and omitting the derivation. Thus
$\mathfrak c$ acts on $\operatorname{sp}H$ in every type, and the
coproduct specializes to the primitive coproduct.

\begin{lemma}\label{lem:diagonal}
Let $W_1,W_2$ be two such limits with the same finite top weight
$\nu$ and dimension $N$. Write $H_j=H(W_j)$ and set
\[ J=P_v(\bar w_1,\bar w_2)\subset H_1\oplus H_2. \]
Then $\operatorname{sp}J$ and both $\operatorname{sp}H_j$ are quotients
of the graded local Weyl module of weight $\nu$. If
$\dim\operatorname{sp}J\le N$, the projections of $J$ give pointed
graded isomorphisms $H_1\simeq J\simeq H_2$.
\end{lemma}

\begin{proof}
The entire weight space $(W_j)_\nu$ is spanned by $w_j\in G_0W_j$.
Thus weight $\nu$ occurs in $H_j$ only in degree zero. The degree-zero
part of $J$ is generated by $(\bar w_1,\bar w_2)$ under $U_v(\mathfrak g)$.
It is the diagonal copy of the simple module of highest weight $\nu$,
so $J_\nu$ is also a single line.
These properties persist under reduction by the degree and weight
decomposition of each cyclic lattice.

Consequently every current of nonzero finite weight in the positive
rational cone annihilates each specialized generator, as does every
current of weight zero and positive degree. This includes the positive
half roots in the hyperspecial case. Together with finite integrability
these are the defining relations of the graded local Weyl module.
Finally, both projections are surjective. Using the cyclic lattice
$L(J)=P_A(\bar w_1,\bar w_2)$ of $J$ itself, we obtain
$N\le\dim J=\dim\operatorname{sp}J$. The asserted upper bound therefore
makes both projections isomorphisms.
\end{proof}

\subsection{The map to the columns}
For now take $A_1^{(1)}$ or any twisted type.
We adapt the arrangement of fundamental factors in \cite[Lemma~5.7]{NaoiT}.
The highest $\ell$-weight monomial of the $k$-th KR module is a product
of $s_k$ fundamental monomials at the corresponding Drinfeld node
\cite[Definition~3.18]{Her}. Arrange their fundamental modules in a row
of length $s_k$. Each has finite top weight $\omega_{r_k}$.
The tensor of the top vectors in column $j$ has weight $\nu_j$.

\begin{lemma}\label{lem:quantum-columns}
For a general line through $\mathbf a$ there is a pointed
$P_v$-homomorphism
\[ W\longrightarrow C_1\otimes\cdots\otimes C_{\max_k s_k}, \]
where $C_j$ is a cyclic limit of the fundamental modules in column
$j$, with the twist $z_k$ on the entry from row $k$.
\end{lemma}
\begin{proof}
Each fundamental module is a loop twist of Kashiwara's fundamental
representation by \cite[Theorem~5.17(ix)]{Kash}. Indeed, the
finite Weyl symmetry and the weight bound imply extremality of its top
weight \cite[Theorem~5.3]{Kash}. In type $A_{2n}^{(2)}$ our $0$
is Kashiwara's $0^\vee$ for the fundamental weights.
For the fixed factors, before applying the twists $z_k$, compare the
valuations of the loop parameters at $v=0$ in Puiseux series as in
\cite[\S9]{Kash}. We use the loop convention of
Section~\ref{subsec:generic}. Extension of scalars preserves the
dimensions of submodules generated by specified vectors.

Order each row by nondecreasing valuation. By
\cite[Theorem~9.2(ii)]{Kash} every nonzero submodule of the row tensor
contains the highest tensor vector. The submodule generated by this vector
is therefore simple. The product of the highest monomials occurs in
the $q$-character of the row by multiplicativity. Every other monomial
has strictly lower weight for the finite Cartan subalgebra of the
Drinfeld presentation. This follows from the two-term fundamental
character in type $A_1^{(1)}$ \cite[(4.3)]{FR} and from
\cite[Theorem~3.4 and Lemma~6.5]{Her} in twisted type. Thus the product
is the highest monomial of a composition factor, necessarily the
prescribed KR module. We use the Drinfeld weight order only to identify
this factor. Its top weight for our finite subalgebra is $s_k\omega_{r_k}$.
In type $A_{2n}^{(2)}$ this follows from the branching rule in
Section~\ref{subsec:generic}. Since this weight has multiplicity one
in the row, the simple submodule constructed above must be that KR
module. This gives the pointed row embeddings.

Now twist row $k$ and its KR submodule by $z_k$. Over $\mathbb K(\mathbf z)$
we can rearrange the rows into columns while preserving the order
within each row. Each exchange involves entries of distinct rows,
so Section~\ref{subsec:generic} gives an isomorphism matching the top
vectors. Each column is generically simple by the same argument,
since it uses at most one entry from each row.

Choose the line so that at its generic point the composite map is
defined and each column is generated by its top vector $w_j$ over
$P_v$. These are finitely many open conditions. In each column form
$N_{R,j}=R P_vw_j$ before reduction. These modules are free of full
rank, so their tensor over $R$ embeds in the ambient tensor.
Since the coproduct preserves $P_v$, the composite takes $N_R$ into
$\bigotimes_j N_{R,j}$. Reducing gives the required map with
$C_j=N_{R,j}/\tau N_{R,j}$, even when several $a_k$ vanish.
\end{proof}

\begin{proposition}\label{prop:quantum-columns}
Let $W$ be a limit along a general line in type $A_1^{(1)}$ or in
any twisted type. There is a pointed graded isomorphism
$\operatorname{sp}H(W)\simeq V_{\mathbf s}$, and the pointed graded
isomorphism class of $H(W)$ depends only on the multiset of pairs
$(r_k,s_k)$.
\end{proposition}
\begin{proof}
In type $A_1^{(1)}$ we also write $D(1,\nu_j)$ for the level-one
Demazure module with finite highest weight $\nu_j$.
In this case the graded local Weyl module of weight $\nu_j$ is
$D(1,\nu_j)$ of dimension $2^{\nu_j(h_1)}=\dim C_j$
by \cite[Theorems~5 and~6]{FL}. In twisted type the proof of
Proposition~\ref{prop:extra-twisted} identifies the local Weyl module
with $D(1,\nu_j)$ and gives the same dimension equality.
By Lemma~\ref{lem:diagonal} and preservation of dimension,
$\operatorname{sp}H(C_j)\simeq D(1,\nu_j)$. For any two realizations
of column $j$, the same Weyl module bounds $\dim\operatorname{sp}J$
by $\dim C_j$. The lemma therefore shows that $H(C_j)$ depends only
on $\nu_j$ up to pointed graded isomorphism.

Give $\bigotimes_j C_j$ the tensor product filtration.
The map in Lemma~\ref{lem:quantum-columns} is filtered since it preserves
the generator and the coproduct preserves total degree. We obtain graded maps
\[ H(W)\longrightarrow\bigotimes_j H(C_j),\qquad \operatorname{sp}H(W)\longrightarrow\bigotimes_j D(1,\nu_j). \]
Indeed the first map carries $L(H(W))$ into $\bigotimes_j L(H(C_j))$
by the integral coproduct. The image of the second map is precisely the
current submodule generated by the tensor of the finite highest vectors.

In $A_1^{(1)}$ this submodule is the fusion product of the simple
$\mathfrak{sl}_2$-modules of highest weights $s_1,\ldots,s_p$ by
\cite[Lemma~5.4]{NaoiT}. The column heights there are $\nu_j(h_1)$.
The identification preserves degree since the cyclic vectors have degree zero.

In twisted type the submodule is $V_{\mathbf s}$ by
Proposition~\ref{prop:extra-twisted}.

In either case the specialized image has dimension
$\dim V_{\mathbf s}=\dim W=\dim\operatorname{sp}H(W)$.
This proves the specialization assertion. It also proves injectivity
before specialization, since a maximal minor of full source rank is a
unit in $A$. The image of $H(W)$ is the $P_v$-submodule generated
by the tensor of the column generators. The pointed graded isomorphism
classes of the columns already depend only on the weights $\nu_j$,
which proves the second assertion.
\end{proof}

\subsection{Reduction to rank one in untwisted type}
We filter each rank-one module by counting occurrences of its own
affine raising generator.

\begin{proof}[Proof of Theorem~\ref{thm:quantum}]
Every limit is cyclic over $P_v$ by construction. In twisted type
and in type $A_1^{(1)}$, Proposition~\ref{prop:quantum-columns}
proves the module assertions. We turn to the other untwisted types.
We first work with a cyclic quantum loop tensor at nonzero parameters.
Its top line is
an eigenline for the Cartan modes, and the positive Drinfeld generators
annihilate it by weight. The tensor is therefore $\ell$-highest weight.

For $i\in I_0$, take the tensor of the rank-one KR modules with
parameter $v_i$, widths $s_k$ and inherited spectral parameters at
the positions $r_k=i$. An empty tensor is trivial. Over $\mathbb C(v)$,
\cite[Lemma~2.4]{NaoiT} identifies this tensor with the submodule
generated by $w$ under the rank-one quantum loop algebra. The lemma
is needed because the rank-one embedding need not preserve the
coproduct. To compare conventions, recall that Naoi uses
$\Delta(E_i)=E_i\otimes1+K_i\otimes E_i$.
Let $(\, ,\, )_v$ be the invariant form normalized by
$(\alpha_i,\alpha_i)_v=2d_i$. On a tensor of weights $\lambda,\mu$,
multiplication by $v^{-(\lambda,\mu)_v}$ intertwines Naoi's coproduct
with ours, as one checks on the Chevalley generators using level zero.
Iterating and normalizing on the highest tensor gives pointed isomorphisms
in both full rank and rank one.

Let $\Psi_i$ denote Beck's rank-one embedding and $T_w$ the braid
operators. Write $w'_i=t_{\omega_i^\vee}s_i$. Since
$w'_i\alpha_i=\delta-\alpha_i>0$, the lengths add in
$t_{\omega_i^\vee}=w'_is_i$. At level zero we have
\[ \Psi_i(E_0)=-K_i^{-1}T_{t_{\omega_i^\vee}}(F_i)=T_{w'_i}(E_i). \]
The first equality follows from \cite[(2.1), (2.5)]{NaoiT}. For the
second use $T_i(F_i)=-K_i^{-1}E_i$ and
$T_{w'_i}(K_i)=K_i^{-1}$ \cite[\S2 and Proposition~3.8]{Beck}.
This positive root vector has degree one. The braid operators preserve
Lusztig's divided power form, so triangular decomposition places the
vector in its positive part. The quantum factorials are units at $v=1$,
hence $\Psi_i(E_0)\in P_A$. The specialized braid operators are
invertible, so this vector specializes to a nonzero multiple of
$f_i\otimes u$ \cite[\S6]{Beck}.

We explain why this gives a pointed rank-one map over $\mathbb K(\tau)$.
Start with the KR modules at parameter one and give them independent
twists, absorbing the original parameters into the coordinates.
The rank-one factors acquire the same twists, since $\Psi_i(E_0)$
has degree one and $\Psi_i(F_0)$ has degree $-1$
\cite[(2.1), (2.5)]{NaoiT}. Intertwining the Chevalley generators
and matching the highest tensors are linear equations for the map,
with Laurent polynomial coefficients in the twists. After the
coproduct comparison above, Naoi's lemma gives a solution on the
dense set of cyclic tuples with coordinates in $\mathbb C(v)$. If
the system were generically inconsistent, the ranks of the coefficient
and augmented matrices would differ on a nonempty open set. Thus a
pointed solution exists over the rational function field.

Restrict the map to the generic point of a general line through
$\mathbf a$. We may impose the conditions for the rank-one limits
at every node simultaneously. Indeed, projection to the positions
$r_k=i$ followed by fixed nonzero rescalings is surjective on
directions. The rank-one parabolic generators act through $P_v$
and respect the filtration by the calculation of $\Psi_i(E_0)$.
The map therefore carries the rank-one cyclic lattice over $R$ into
$N_R$. Reduction gives a pointed filtered map $W_i\to W$ from the
rank-one limit. We need no injectivity on reduction.

The induced map on associated graded modules carries the cyclic
lattice at $v=1$ into $L(H(W))$, since $\Psi_i(E_0)\in P_A$.
It therefore gives a pointed map
$\operatorname{sp}H(W_i)\to\operatorname{sp}H(W)$ for the simple-root
copy of $\mathfrak{sl}_2[u]$, up to rescaling $u$.

Let $x$ denote the specialized generator. By the rank-one case of
Proposition~\ref{prop:quantum-columns} and the presentation in
\cite[Theorem~3.3]{NaoiT}, for $r\ge1$ and $n\ge0$ we have
\begin{equation}\label{eq:quantum-relations}
 [z^n]\Big(\sum_{a\ge0}(f_i\otimes u^a)z^a\Big)^r x=0
 \qquad\text{if}\qquad n+r>\sum_{k:r_k=i}\min(r,s_k).
\end{equation}
Here $[z^n]$ extracts the coefficient of $z^n$, of index $-n-r$
in Naoi's Laurent series. Replacing $u$ by $cu$, $c\ne0$, multiplies
this coefficient by $c^n$. Together with the highest weight relations,
\eqref{eq:quantum-relations} for all finite $i$ give the defining relations
of $V_{\mathbf s}$ by the same theorem in full rank.
The resulting pointed graded surjection onto $\operatorname{sp}H(W)$
is an isomorphism by equality of dimensions.

Finally, for two limits with the same multiset of pairs, form
$J$ as in Lemma~\ref{lem:diagonal}. At each node
Proposition~\ref{prop:quantum-columns} identifies the two graded
rank-one modules by a pointed isomorphism. Mapping their common module into
the two summands gives a rank-one map into $J$ sending the generator
to $(\bar w_1,\bar w_2)$. Its cyclic lattice maps into $L(J)$
since the rank-one generators act through $P_A$. Therefore
\eqref{eq:quantum-relations} hold in $\operatorname{sp}J$ as well.
Naoi's presentation gives $\dim\operatorname{sp}J\le\dim V_{\mathbf s}$,
so both projections are isomorphisms by the lemma.

We have proved the module assertions for a general line through
each $\mathbf a$. Every cyclic tensor at nonzero parameters occurs
as such a limit. Specialization preserves the graded weight
multiplicities, so the character identity follows from
Theorem~\ref{thm:main}.
\end{proof}

\smallskip\noindent\emph{Example.}
In $A_2^{(2)}$ the fundamental module restricts to the sum of the
two-dimensional simple module and a trivial line by \cite[Theorem~9.1]{Her}.
The first summand is $G_0 W$. The operator $E_0$ has finite weight
$-\omega_1=-\alpha_1/2$ and commutes with $F_1$, so it must carry
$w$ to a nonzero vector of the trivial line by Lemma~\ref{lem:parabolic}.
Thus $\operatorname{ch}_t\operatorname{gr}_G W=e^{\omega_1}+e^{-\omega_1}+t$.

For cyclic $W$ and a simple finite quantum group module $V_v(\lambda)$,
Theorem~\ref{thm:quantum} and Corollary~\ref{cor:main} give
\[ \sum_{d\ge0} t^d [G_dW/G_{d-1}W:V_v(\lambda)]=M_\infty(W,\lambda,t^{-1}). \]
Thus in the $G_2^{(1)}$ example of Section~\ref{sec:fermionic}
the two copies of $V_v(5\omega_1+\omega_2)$ occur in degrees one
and two for every cyclic choice of spectral parameters.

\subsection{A common basis over parameter space}
Write $H_{\mathbf s}$ for the graded module with generator in
Theorem~\ref{thm:quantum}. Recall $\mathcal N=S P_vw$ over
$S=\mathbb K[z_1,\ldots,z_p]$. For $\mathbf a\in \mathbb K^p$ let
$\mathcal N_{\mathbf a}$ denote its fiber with the induced filtration.
The \emph{Rees module} of this filtration is
$\sum_{d\ge0} t^d G_d\mathcal N_{\mathbf a}\subset\mathcal N_{\mathbf a}[t]$,
with $E_0$ acting by $tE_0$ and all degree-zero generators acting as before.

\begin{theorem}\label{thm:family}
Choose words $y_1,\ldots,y_n$ in the generators of $P_v$ whose
values on the generator of $H_{\mathbf s}$ form a homogeneous basis.
Write $m_j=\deg y_j$. Then
\[ \mathcal N=\bigoplus_j S y_jw,\qquad G_d\mathcal N=\bigoplus_{m_j\le d}S y_jw . \]
The filtered $P_v$-module is independent of the order of the factors, with
each variable attached to its factor. There are canonical graded
isomorphisms preserving the generators
\[ \mathcal N_{\mathbf 0}\simeq H_{\mathbf s},\qquad \operatorname{gr}_G\mathcal N\simeq S\otimes_{\mathbb K} H_{\mathbf s}. \]
The filtration and passage to the associated graded commute with
arbitrary base change on $S$. For every $\mathbf a\in \mathbb K^p$, pullback
along $t\mapsto t\mathbf a$ gives the Rees module of
$\mathcal N_{\mathbf a}$.
\end{theorem}

\begin{proof}
At a cyclic point of the torus the classes of the $y_jw$ form a
basis of the associated graded by Theorem~\ref{thm:quantum}. Thus
the vectors form an adapted basis there and are generically independent.
For a word $x$ of degree $d$ in $P_v$ write
\[ xw=\sum_j c_j(\mathbf z)y_jw,\qquad c_j\in \mathbb K(\mathbf z). \]
Suppose $c_j$ has a pole of order $m>0$ on an irreducible divisor
$f=0$ in $\mathbb K^p$. Choose a smooth point $\mathbf a$ there at which
$f^m c_j$ is a unit. A general line through $\mathbf a$ satisfies
the open conditions in the proof of Theorem~\ref{thm:quantum},
meets the divisor transversely and has generically independent
columns $y_jw$. Thus the restriction of $c_j$ has order $-m$ at
$\tau=0$.

The proof of Theorem~\ref{thm:quantum} gives
$H(W^{\rm lim})\simeq H_{\mathbf s}$, so the $y_jw$ reduce to a
basis of $N_R/\tau N_R$. By Nakayama's lemma and full rank they
form an $R$-basis of $N_R$. Hence every coordinate of $xw\in N_R$
is regular at $\tau=0$, a contradiction. This excludes poles even
on the coordinate hyperplanes. Since $S$ is factorial, each $c_j$
lies in $S$.

Each $c_j$ is homogeneous of degree $d-m_j$, so it vanishes for
$m_j>d$ and is constant for $m_j=d$. This proves the filtration formula.
The terms with $m_j=d$ give both the class of $xw$ in the associated
graded and its value at the origin. At any cyclic point of the torus
these constants are precisely the coordinates in $H_{\mathbf s}$.
This proves the graded isomorphisms. The common basis gives the
base change assertion.

Along $t\mathbf a$, send $y_jw$ to $t^{m_j}(y_jw)_{\mathbf a}$.
This identifies two $\mathbb K[t]$-bases. Since
$c_j(t\mathbf a)=t^{d-m_j}c_j(\mathbf a)$ for $m_j\le d$, the map
sends $xw$ to $t^d(xw)_{\mathbf a}$. Hence it intertwines the
$P_v$-actions and is independent of the basis. Finally the generic
isomorphism between two orders and its inverse preserve the $S$-spans
of words on the generators in every filtration step.
\end{proof}

Base change varies the spectral parameters with $v$ indeterminate.
At $v=1$ we use the lattice of Theorem~\ref{thm:quantum}.

\smallskip\noindent\emph{Independence of the curve.}
Let $A'$ be an $S$-algebra that is a domain. If $w$ generates the
ambient tensor over $\operatorname{Frac}(A')$ under $P_v$, then
$A'\otimes_S\mathcal N\to A'P_vw$ is a filtered isomorphism.
Indeed, it is an isomorphism over the fraction field, its source
is free, and words of degree at most $d$ span both $d$-th steps.
Thus every integral curve through $\mathbf a$ with cyclic generic
tensor gives the same pointed filtered limit $\mathcal N_{\mathbf a}$.

\smallskip\noindent\emph{Two fundamental factors in $A_1^{(1)}$.}
The map $\mathcal N_{\mathbf a}\to\mathcal W_{\mathbf a}$ can have
a kernel. For the parameters $a,b$ above the basis is
$w,F_1w,F_1^{(2)}w,E_0w$, with $w=x_{++}$. The identity
\[ E_0w-avF_1w=(b-av^2)x_{+-} \]
shows that at $b=av^2$ the left side spans the kernel. Its class
in degree one of the associated graded is nonzero. Thus the cyclic
fiber has graded dimension $3+t$ even at the origin, where $E_0$
acts by zero on the ambient tensor.

\smallskip\noindent\emph{Two fundamental factors in $A_2^{(2)}$.}
Write $e=E_1$, $f=F_1$ and $X=E_0$. Choose vectors $x_+,x_0,x_-$ of
finite weights $1,0,-1$ with $fx_+=x_-$ and $ex_-=x_+$. They form one
string of color zero, so after a fixed loop twist and rescaling $x_0$
we have $Xx_+=x_0$ and $Xx_0=x_-$. For parameters $a,b$ and
$w=x_+\otimes x_+$ consider
\[ w,\ fw,\ f^2w,\ Xw,\ fXw,\ X^2w,\ eX^3w,\ X^3w,\ XeX^3w . \]
Let $\Delta=ab(b^2-v^4a^2)$. In the ordinary tensor basis, the
determinants in weights $1,-1,0$ are, up to nonzero scalars in $\mathbb K$,
$\Delta,\Delta,\Delta(b^2+v^6a^2)$, respectively. We obtain them by
applying the coproduct with $K_0x_\pm=v^{\mp2}x_\pm$,
$K_1x_\pm=v^{\pm4}x_\pm$. The two extreme weights contribute units.

The vectors are generically independent, and their degrees give
$3+2t+t^2+2t^3+t^4$, the graded dimension in Section~\ref{sec:fermionic}.
They therefore span each filtration step generically. Their classes
give a basis of $H_{\mathbf s}$, so by Theorem~\ref{thm:family} the
vectors form a basis over $\mathbb K[a,b]$. If exactly one parameter
vanishes, the first six images are independent and $X^3=0$ on the
ambient tensor. At the origin only the first three images survive.
The cyclic fiber has dimension nine throughout. Along $(a,b)=(t,t)$
and $(t,v^2t+t^2)$ the determinant vanishes to orders $14$ and $17$,
respectively. Both curves give the same filtered limit at the origin.

\appendix

\section{Finite Demazure calculations}\label{app:energy}

We construct the vertices of Lemma~\ref{lem:comparison} in the highest
component $B(s_*\Lambda_0)$ of $B(\Lambda_0)^{\otimes s_*}$, where $s_*=c+1$.
Let $\nu=c\omega_r$ and $a=c-1$. For $\xi$ in the translation lattice,
write $[\xi]$ for the extremal vertex of weight $t_\xi\Lambda_0$ and
$[\xi_1,\ldots,\xi_{s_*}]$ for a tensor of such vertices. In particular
$[0]=u_{\Lambda_0}$. We use fundamental weight coordinates.

For $\xi=\sum_{i=1}^n b_i\omega_i$ the simple coroot coordinates of
$[\xi]$ are $d(\xi)=(1-\langle h_\theta,\xi\rangle,b_1,\ldots,b_n)$.
The coefficients of $h_\theta$ are $(2,3,2,1)$ in $F_4$ and $(1,2)$ in
$G_2$. Write $R_i,\Phi_i$ for the raising and lowering lengths in the
ambient tensor. On $[\xi]$ these are $(-d_i(\xi))_+$ and $(d_i(\xi))_+$.
On the Demazure crystal $R_i$ is the adjusted raising length of
Section~\ref{sec:intrinsic}.
\[
\begin{array}{ccc}
\toprule
 & F_4,\ r=3 & G_2,\ r=1\\
\midrule
\nu &(0,0,2,0)&(3,0)\\
\chi &(-3,0,2,2)&(3,-2)\\
\midrule
Y_1 &[\chi,(-2,1,0,2),0]&[\chi,(3,-1),0,0]\\
Y_2 &[\chi,(-2,1,2,-2),(0,-1,0,2)]&[\chi,(-3,2),(3,-1),(3,-1)]\\
Q_1 &[\nu,0,0]&[\nu,0,0,0]\\
Q_2 &[\nu,(1,0,0,2),(-1,0,2,0)]&[\nu,\nu,\nu,\nu]\\
\bottomrule
\end{array}
\]
For every weight in the table, reflecting at negative coordinates of
$d(\xi)$ gives $(1,0,\ldots,0)$. This verifies membership in the orbit
of $\Lambda_0$ modulo $\delta$. The norm fixes the missing
$\delta$-coordinate, and the extremal weight space is one-dimensional.

We have $d_0(\chi)=a$, and all factors to its right in $Y_i$ have
nonnegative zeroth coordinate. Thus $R_0(Y_i)=0$, and to obtain
$Z_i=\widetilde f_0^aY_i$ we replace $\chi$ by $\chi+a\theta$.
The tensor rule also gives $Q_j^+=Q_j$.

\smallskip\noindent\emph{The tensor calculation.}
Take $M=6$ in $F_4$ and $M=1$ in $G_2$. On each factor apply
Kashiwara's similarity $B(\Lambda_0)\to B(M\Lambda_0)$
\cite[Theorem~3.1]{KashSim} followed by the highest component embedding
into $B(\Lambda_0)^{\otimes M}$. Similarity commutes with reflection
along a full string, so $[\xi]$ becomes $M$ consecutive copies of itself.
The tensor rule multiplies all string lengths and operator exponents by $M$.

For color $i$ each copy contributes $d_i$ plus signs if $d_i>0$
and $-d_i$ minus signs otherwise.
Cancel adjacent $+-$ pairs until none remain. Dividing the remaining
minus and plus counts by $M$ gives $R_i,\Phi_i$ even after the copies
have ceased to agree. For $\widetilde e_i^k$ select the rightmost $Mk$
uncancelled minus signs, and for $\widetilde f_i^k$ the leftmost $Mk$
uncancelled plus signs. In each calculation below a selected copy has
all its original signs selected, so it traverses its full string.
We replace $d$ by $s_i d=d-d_i(a_{ji})_{j\in I}$.

\smallskip\noindent\emph{Demazure membership.}
Starting at $d(-\nu)$, reflect at a most negative coordinate and record
the index until the weight is dominant. Break ties by the smaller index.
This gives a reduced word for $t_{-\nu}$. Indeed, the translation is
minimal modulo the finite Weyl group since it sends positive finite roots
to positive roots. Each reflection removes a left descent of the minimal
representative. The word starts with $r$ and has length $42$ in $F_4$
and $10$ in $G_2$. For each $Y_i,Z_i,Q_i$, maximal raises in the
recorded order give the highest tensor, hence also $[0,\ldots,0]$ before
dilation by injectivity. Reversing the raises proves membership in
$B_{t_{-\nu}}(s_*\Lambda_0)$. Since the Demazure crystal is stable under raising, it contains the entire
segment from $Z_i$ to $Y_i$.

\smallskip\noindent\emph{The finite Weyl group elements.}
For the two comparisons in Lemma~\ref{lem:comparison} we use
\[ \rho=s_1s_2s_3s_4s_2s_3,\quad \sigma=s_1s_2s_3s_4\quad(F_4),\qquad \rho=\sigma=s_2s_1\quad(G_2). \]
For both $j$, applying the reflections from right to left gives
$R_0((Q_j)_\rho)=0$. For $\sigma$ the length is $1$ in $F_4$ and $0$
in $G_2$. For instance, in $F_4$ the zeroth coordinates of the
factors of $(Q_2)_\rho$ and $(Q_2)_\sigma$ are $(1,0,2)$ and $(-1,0,0)$.

For $\gamma=1,\rho,\sigma$ obtain a reduced expression for $\gamma w_0$
by starting at $\gamma\sum_{i\in I_0}\omega_i$ and reflecting at the least
finite index with positive coroot coordinate until the weight is antidominant.
The letters in the order recorded give the required word. Maximal raises
along the word for $\rho w_0$ give the same vertex as along $w_0$
for each $Y_i,Z_i$. The same test with $\sigma w_0$ holds for every
intermediate $v$ of \eqref{eq:pi} in their projections. This verifies
the two finite Demazure conditions in Lemma~\ref{lem:comparison}.

\smallskip\noindent\emph{Projections.}
The table lists the successive positive exponents $R_0(b)-a$ in
\eqref{eq:pi}. A dash means that the initial finite highest vertex
already satisfies $R_0\le a$.
\[
\begin{array}{ccccccc}
\toprule
 &Y_1&Y_2&Z_1&Z_2&Q_1&Q_2\\
\midrule
 F_4&4&4,1&4,1&4&2&6,2\\
 G_2&-&2&1&-&-&6\\
\bottomrule
\end{array}
\]
For example, consider $Q_1=[\nu,0,0]$ in $F_4$. Since $d_0(\nu)=-3$,
the projection first raises twice in color zero. After dilation this selects
twelve signs and reflects the last four of the six copies of $[\nu]$.
The next maximal raises, in colors $1,2$, reflect these same four copies,
changing their finite weights to $(0,3,-4,0)$. In color $3$ the first
two copies contribute four plus signs, cancelling the four minus signs
of the third copy. Only the last three of the six copies are reflected in
colors $3,4$. The first six finite weights are now two copies of $\nu$,
one of $(0,3,-4,0)$ and three of $(0,-1,0,4)$. This explains the choice
$M=6$. The resulting tensor is finite highest with $R_0=1$.

The two projections of the $Y_i$ agree as tensors. Their common value
$p_*$ has finite weight $\omega_2$ in $F_4$ and $2\omega_2$ in
$G_2$. For instance, in $G_2$ the finite highest vertex of the component of $Y_2$
is $[(0,1),(0,1),(0,1),(0,1)]$. Each factor contributes one minus sign
in color zero. Raising twice replaces the last two factors by $[0]$, giving
$\pi(Y_2)=[(0,1),(0,1),0,0]=Y_1^+$.

For each $i$ the projections of $Z_i$ and $Q_i$ also agree as tensors.
Their common value is finite highest, has $R_0=a$, and has finite weight
$c\lambda_i$, where $\lambda_i=\operatorname{wt}(x_i)$.
Before each maximal raise along the word for $t_{-\nu}$, the lowering
length in that color is divisible by $c$. Thus Lemma~\ref{lem:one-congruence}
places the vertex in the image of $S_c$. Since $a>0$, its zeroth raising
length in $P$ is $s_*+a=2c$. Its preimage belongs to $\mathcal A_{s_*}$,
where Proposition~\ref{prop:pure-strings} identifies it as $x_i$.
Hence $\pi(Z_i)=\pi(Q_i)=p_i$, as required.

The accompanying program \texttt{anc/verify\_finite.py} checks each calculation.

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT 6.0 Pro, ChatGPT 6.2 Astra and Codex to explore
and review proofs, revise the exposition and check examples.
The author takes full responsibility for the mathematical content.

\end{document}